\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathtools}
\usepackage{esint}
\usepackage{microtype}
\usepackage[margin=32mm,top=29mm,bottom=30mm]{geometry}
\usepackage[shortlabels]{enumitem}
\usepackage{aliascnt}
\usepackage[numbers,sort&compress]{natbib}
\let\citetn\citet 
\let\citet\citep 
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalise,nameinlink,noabbrev]{cleveref}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\crefname{definition}{Definition}{Definitions}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{remark}{Remark}{Remarks}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Poi}{\mathcal P}
\newcommand{\q}{\mathbf q}
\newcommand{\Wb}{W^{b,p}}
\title[Ordinary and boundary costs in random matching]{Equality of the ordinary and boundary asymptotic costs for the random matching problem}
\author{Michael Goldman}
\address{Univ Paris Est Creteil, CNRS, LAMA, F-94010 Creteil, France}
\email{michael.goldman@cnrs.fr}
\urladdr{https://orcid.org/0000-0002-9523-9721}
\author{Martin Huesmann}
\address{Institut f\"ur Mathematische Stochastik, Universit\"at M\"unster, Orl\'eans-Ring 10, 48149 M\"unster, Germany}
\email{martin.huesmann@uni-muenster.de}
\author{Dario Trevisan}
\address{Dipartimento di Matematica, Universit\`a di Pisa, Largo Bruno Pontecorvo 5, 56127 Pisa, Italy}
\email{dario.trevisan@unipi.it}
\urladdr{https://orcid.org/0000-0002-4563-5638}
\author{Arthur Wachtel}
\address{Institut f\"ur Mathematische Stochastik, Universit\"at M\"unster, Orl\'eans-Ring 10, 48149 M\"unster, Germany}
\email{arthur.wachtel@uni-muenster.de}
\date{\today}
\begin{document}
\begin{abstract}
For a stationary random measure on $\R^d$, $d\ge3$, we show that the periodic,
ordinary and boundary $p$-transport costs to Lebesgue measure on large cubes
have the same limit per unit volume, for every $p\ge1$. We assume the
concentration hypothesis of Huesmann, Goldman and Trevisan, a centering
condition on the optimal stationary displacement and, for $p=1$, that the
measure is atomic. This extends their quadratic result. The theorem applies to
compound Poisson measures with exponentially integrable marks and, for $p>1$ and
$d\ge5$, to Brownian interlacements. In particular, it gives the equality of
the ordinary and boundary constants conjectured by Caglioti, Goldman, Pieroni
and Trevisan, and, through an identity of Xu, of the Barthe--Bordenave
constants for bipartite matching when $1\le p<d/2$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
\subsection{Random matching constants}
Let $X_1,\ldots,X_n$ and $Y_1,\ldots,Y_n$ be independent uniform points in the
unit cube of $\R^d$ and let $p\ge1$. The random bipartite matching problem asks
for the asymptotic behaviour of
\[
\min_{\sigma}\sum_{i=1}^n|X_i-Y_{\sigma(i)}|^p,
\]
the minimum being over all permutations of $\{1,\ldots,n\}$. A closely related
semi-discrete problem replaces one of the two samples by the uniform measure.
For the linear cost the order of magnitude of the matching cost was determined
by \citet{AjtaiKomlosTusnady1984} in dimension two and by
\citet{talagrand1992matching} in higher dimensions. In dimension $d\ge3$ a
typical point is matched at distance of order $n^{-1/d}$, so that the cost is of
order $n^{1-p/d}$ (see \citep{GoldmanTrevisan} for every $p\ge1$), and the
question is whether $n^{p/d-1}$ times the cost converges.

In the language of transport on large cubes, this asks for the existence of a
limiting cost per unit volume. \citetn{dobric1995asymptotics} proved
convergence for uniform samples when $p=1$ and $d\ge3$.
\citetn[Theorem~2]{barthe2013combinatorial} proved almost sure convergence of
the bipartite matching cost of uniform samples for $0<p<d/2$, and
\citetn[Theorem~2]{dereich2013constructive} proved convergence of the expected
transport cost between the empirical measure and the uniform distribution for
$1\le p<d/2$. In both works the restriction $p<d/2$ comes from the
fluctuations of the number of points: a discrepancy of order $L^{d/2}$ between
the masses in a cube of side $L$, repaired by edges of length of order $L$,
costs $L^{p+d/2}$, which is negligible with respect to the volume only when
$p<d/2$. \citetn{GoldmanTrevisan} removed this restriction and proved
convergence of the expected cost for every $p\ge1$ and $d\ge3$, using
subadditivity together with a PDE ansatz in the spirit of
\citet{ambrosio2019pde} and of the prediction of
\citet{caracciolo2014scaling}.

Subadditivity arguments naturally produce two constants. Ordinary transport
on a cube is subadditive up to errors, which gives the upper constant. For the
lower bound one needs a superadditive functional, in which mass may be
exchanged with the boundary of the cube. \citetn{barthe2013combinatorial}
penalize each unmatched point by the $p$th power of its distance to the
boundary and obtain a lower constant $\beta_p'(d)$ defined through Poisson
samples \citep[Lemma~27]{barthe2013combinatorial}; in
\citet{dereich2013constructive} the uniform measure may leak to the boundary;
and \citetn{CGPT} use the boundary transport cost $W^{b,p}_Q$ of
\citet{FigalliGigli2010}, in which mass may be sent to and received from the
boundary at the price of the distance, and show that the corresponding semi-discrete constant exists and is positive
\citep[Proposition~A.3]{CGPT}. All these authors expect the lower and upper
constants to coincide. Barthe and Bordenave write that they strongly suspect
$\beta_p(d)=\beta_p'(d)$ \citep[Section~1]{barthe2013combinatorial}; Dereich,
Scheutzow and Schottstedt conjecture the equality of the constants with and
without leakage \citep[Remark~2]{dereich2013constructive}; and
\citetn[Remark~1.3]{CGPT} record the conjecture that the boundary and ordinary
constants coincide for every $p$ and $d$, noting that this is known only for
$p=2$. For $p=2$ and $d\ge3$ the equality is due to
\citet{HGT}, who compare the ordinary and boundary costs for general
stationary random measures with quadratic cost; for $p\ne2$ the extension of
their argument is obstructed by the lack of an analogue of the quadratic
identity relating the optimal displacement to the gradient of a dual potential.
\citetn{HW} recently identified the limit of the boundary cost per unit volume
with the cost of the optimal stationary allocation for the Poisson process,
for every $p\ge1$, and
state that the comparison with the ordinary cost remains open for $p\ne2$
\citep[Remark~1.4]{HW}.

In this paper we prove the equality of the periodic, ordinary and boundary
constants in expectation, for every $p\ge1$ and $d\ge3$, for semi-discrete
matching and for bipartite matching. For semi-discrete matching this gives,
through the bounds recalled in \citet[Theorem~1.1]{HGT}, the existence of the
limit of $n^{p/d}\E W_p^p(\frac1n\sum_i\delta_{X_i},\lambda)$ for samples of a
general law $\lambda$ (\cref{cor:nonuniform}), which is the question raised in
\citet[Section~1.1]{HGT}. For bipartite matching it gives
$\beta_p(d)=\beta_p'(d)$ when $1\le p<d/2$, and therefore, by
\citet[Theorem~2]{barthe2013combinatorial}, an almost sure limit for samples
with general densities (see \cref{sec:applications}, where we also discuss the
constants of Dereich, Scheutzow and Schottstedt). All these results are
consequences of a single theorem (\cref{thm:general}) on transport towards a
stationary random measure satisfying the concentration hypothesis of
\citet{HGT}, applied to \emph{compound} (independently marked) Poisson
measures. The same theorem extends the quadratic result of \citet{HGT} for
the occupation measure of Brownian interlacements to every $p>1$ in
dimension $d\ge5$.

\subsection{The setting and the three costs}\label{subsec:model}
Let $d\ge3$ and let $\nu$ be a random locally finite Borel measure on $\R^d$. We
assume:
\begin{enumerate}[({A}1)]
\item\label{A1} (stationarity) the law of $\nu$ is invariant under translations,
and $\E\nu([0,1)^d)=1$;
\item\label{A2} (concentration) there is $\alpha\in[0,d-2)$ such that for every $q\ge1$,
every cube $Q$ with $\operatorname{diam}Q\ge1$ and every bounded Borel $f\ge0$ on $Q$,
\begin{equation}\label{eq:A2}
\Bigl\|\int_Qf\,d\nu-\int_Qf\,dx\Bigr\|_{L^q(\mathbb P)}\le C_q\operatorname{diam}(Q)^{(d+\alpha)/2}\|f\|_\infty .
\end{equation}
\end{enumerate}
These are the hypotheses of \citet[Assumption~4.1]{HGT}, under which the
quadratic case of our main result is \citet[Theorem~4.3]{HGT}; the condition
$\alpha<d-2$ is their condition $d>2+\alpha$. Our main example is the
\emph{compound} (or marked) Poisson measure: let $\Poi=\{X_i\}$ be a
unit-intensity Poisson point process on $\R^d$, and attach to its points
independent marks $W_i$, independent of $\Poi$, with common law satisfying
\begin{equation}\label{eq:H}
W\ge0,\qquad \E W=1,\qquad \E e^{t_0W}<\infty\quad\text{for some }t_0>0.
\tag{H}
\end{equation}
Then $\nu^W=\sum_iW_i\delta_{X_i}$ satisfies \ref{A1}--\ref{A2} with $\alpha=0$
(\cref{lem:marks}). Points with mark zero do not contribute to $\nu^W$; its atoms
are the points $X_i$ with $W_i>0$. Unit marks give the Poisson process and
exponential marks are related to bipartite matching (\cref{sec:applications}).
Another example is the occupation measure of Brownian interlacements, with
$\alpha=2$ (\cref{subsec:interlacements}).

For each real $L>0$ put
\begin{equation}\label{eq:cube-basic}
Q_L=(0,L)^d,\quad \nu_L=\nu|_{Q_L},\quad \Sigma_L=\nu(Q_L),\quad a_L=\Sigma_L/L^d,
\quad\lambda_L=a_L\mathbf1_{Q_L}dx.
\end{equation}
The finite measures $\lambda_L$ and $\nu_L$ have the common total mass
$\Sigma_L$ (possibly zero). For finite measures $\mu,\lambda$ of equal mass,
$\Pi(\mu,\lambda)$ is the set of their couplings; no normalization by the mass
is made. Let $\rho_L(x)=\operatorname{dist}(x,Q_L^c)$, let
$d_L^{\rm per}(x,y)=\min_{k\in\mathbb Z^d}|x-y+Lk|$ be the distance of the flat
torus $\R^d/(L\mathbb Z)^d$, and let
\[
c_{b,p,L}(x,y)=\min\{|x-y|^p,\rho_L(x)^p+\rho_L(y)^p\}.
\]
The \emph{periodic}, \emph{ordinary} and \emph{boundary} costs are
\begin{align}
T_L&=\inf_{\pi\in\Pi(\lambda_L,\nu_L)}\int d_L^{\rm per}(x,y)^p\,d\pi,\label{eq:torus-cost}\\
U_L&=\inf_{\pi\in\Pi(\lambda_L,\nu_L)}\int|x-y|^p\,d\pi,\label{eq:cost-usual}\\
B_L&=\inf_{\pi\in\Pi(\lambda_L,\nu_L)}\int c_{b,p,L}(x,y)\,d\pi.\label{eq:cost-boundary}
\end{align}
On $\{\Sigma_L=0\}$ all three costs vanish. In the boundary cost a pair $(x,y)$
may be connected directly or through the boundary, at the price
$\rho_L(x)^p+\rho_L(y)^p$; for balanced marginals this is the reservoir
boundary cost of \citet[(2.5)]{CGPT} and \citet[(2.1)]{HW} (see
\cref{rem:reservoir-equivalence}). The exponent $p\ge1$ is fixed throughout and
is suppressed from the notation. For $\nu=\nu^W$ we write $T_L^W,U_L^W,B_L^W$.

\begin{lemma}\label{lem:sandwich}
For every $p\ge1$, $L>0$ and $x,y\in Q_L$,
\begin{equation}\label{eq:cost-sandwich}
c_{b,p,L}(x,y)\le d_L^{\rm per}(x,y)^p\le|x-y|^p.
\end{equation}
Consequently, for every realization,
\begin{equation}\label{eq:finite-sandwich}
0\le B_L\le T_L\le U_L,\qquad
0\le U_L-T_L\le U_L-B_L.
\end{equation}
\end{lemma}
\begin{proof}
The second inequality in \eqref{eq:cost-sandwich} follows by taking $k=0$. For
the first, choose a minimizing $k\in\{-1,0,1\}^d$. If $k=0$, then
$c_{b,p,L}(x,y)\le|x-y|^p=d_L^{\rm per}(x,y)^p$. Otherwise choose a coordinate $j$
with $k_j\ne0$. The corresponding coordinate difference has length $x_j+L-y_j$
or $L-x_j+y_j$, so it is at least $\rho_L(x)+\rho_L(y)$. Hence, since $p\ge1$,
$d_L^{\rm per}(x,y)^p\ge(\rho_L(x)+\rho_L(y))^p\ge\rho_L(x)^p+\rho_L(y)^p$.
Taking infima over the same set of couplings gives \eqref{eq:finite-sandwich}.
\end{proof}

\subsection{Main results}
A stationary coupling of Lebesgue measure and $\nu$ is a coupling whose joint
law with $\nu$ is invariant under translations
(\cref{def:invariant-couplings}; a coupling using additional randomness can
be averaged over it given $\nu$, which preserves the cost); its specific cost is the expected cost per
unit volume of source. Let
\[
e_\nu=e_\nu(p,d)=\inf\{\text{specific $p$-cost of stationary couplings of }dx\text{ and }\nu\},
\]
and let $\mathcal I$ be the $\sigma$-algebra of events invariant under all translations.

\begin{theorem}\label{thm:general}
Let $d\ge3$, $1\le p<\infty$, and let $\nu$ satisfy \ref{A1}--\ref{A2}. If $p=1$, assume
moreover that $\nu$ is almost surely purely atomic. Then $e_\nu<\infty$ (proved in \cref{cor:stationary-lower}), and there
is a unique optimal stationary coupling of $dx$ and $\nu$; it is induced by a
translation-equivariant map $T_\nu$, whose displacement has the form
$x-T_\nu(\omega,x)=\beta_\nu(\tau_x\omega)$. Assume in addition the centering condition
\begin{equation}\label{eq:centering}
\E[\beta_\nu\mid\mathcal I]=0.
\end{equation}
Then, along all real $L\to\infty$,
\begin{equation}\label{eq:main}
\lim_{L\to\infty}L^{-d}\E\bigl[U_L-B_L\bigr]=0,
\end{equation}
and the three specific costs have the common limit
\begin{equation}\label{eq:constant-equality}
\lim_{L\to\infty}L^{-d}\E T_L
=\lim_{L\to\infty}L^{-d}\E U_L
=\lim_{L\to\infty}L^{-d}\E B_L=e_\nu(p,d).
\end{equation}
Moreover $e_\nu>0$ unless $\nu$ is almost surely Lebesgue measure.
\end{theorem}

The centering condition \eqref{eq:centering} holds in each of the following
cases (\cref{prop:centering}): $p=2$; or the law of $\nu$ is ergodic and invariant
under the reflection $x\mapsto-x$. Under \ref{A1}--\ref{A2}, \eqref{eq:centering}
is equivalent to convergence of $L^{-d}\E U_L$ to $e_\nu$
(\cref{prop:centering-necessary}). It can fail even with $\alpha=0$
(\cref{rem:noncentered}). A randomly shifted lattice shows that \ref{A1}
and centering alone do not suffice (\cref{rem:A2-needed}).
For $p=2$, \cref{thm:general} thus contains \citet[Theorem~4.3]{HGT}, of which it
gives a different proof. For $p=1$ and diffuse $\nu$ we do not know whether the
optimal stationary coupling is unique.

\begin{theorem}\label{thm:main}
Let $d\ge3$, $1\le p<\infty$, and let the marks satisfy \eqref{eq:H}. Then
\cref{thm:general} applies to $\nu=\nu^W$: with $e_W(p,d)=e_{\nu^W}(p,d)$, we have
$0<e_W(p,d)<\infty$, the optimal stationary coupling of $dx$ and $\nu^W$ is unique and
induced by a translation-equivariant map, and
\begin{gather*}
\lim_{L\to\infty}L^{-d}\E\bigl[U_L^W-B_L^W\bigr]=0,\\
\lim_{L\to\infty}L^{-d}\E T_L^W
=\lim_{L\to\infty}L^{-d}\E U_L^W
=\lim_{L\to\infty}L^{-d}\E B_L^W=e_W(p,d).
\end{gather*}
\end{theorem}

\Cref{thm:main} has two specializations, derived in \cref{sec:applications}.
\begin{itemize}
\item \emph{Unit marks} $W\equiv1$. Then $\nu$ is the Poisson process and
$e_1(p,d)$ is the cost $e_*(p,d)$ of the optimal stationary allocation of
\citet{HS}. \Cref{cor:fixed-n} gives the conjecture recorded in \citet{CGPT} for every
$p\ge1$, $d\ge3$, and \cref{cor:nonuniform} the limit for samples of a
general law.
\item \emph{Exponential marks} $W\sim\mathrm{Exp}(1)$. By the averaging
identity of \citet[Theorem~2]{Xu2026}, the expected marked costs are exactly
Poisson mixtures of the expected bipartite assignment costs.
\Cref{thm:bi-equality} gives the equality of the periodic, ordinary and
boundary constants of bipartite matching for every $p\ge1$, $d\ge3$, and
\cref{cor:BB} gives $\beta_p(d)=\beta_p'(d)$ for $1\le p<d/2$, together with
its consequence for general densities.
\end{itemize}
For the occupation measure of Brownian interlacements, \cref{cor:interlacements}
gives the equality of the three constants for every $p>1$ in dimension $d\ge5$;
the case $p=2$ is \citet[Theorem~4.3]{HGT}.

\subsection{Strategy of the proof}\label{subsec:strategy}
By \cref{lem:sandwich} the main point is $\E U_L\le\E B_L+o(L^d)$. For
$p=2$ this is \citet[Theorem~4.3]{HGT}, whose proof combines a deterministic
boundary repair \citep[Theorem~3.7]{HGT} with a control of the displacement
flux through the Kantorovich potential: $g=\nabla u/2$, so that
$\nabla u\cdot\nabla\eta=\operatorname{div}(u\nabla\eta)-u\Delta\eta$ can be estimated
through oscillation bounds on $u$. No such representation is available for
$p\ne2$. We keep the boundary repair and replace the potential by two
qualitative mechanisms, which are the new part of the argument.

\emph{1. Strong screening} (\cref{sec:screening}). Let $\pi_L$ be a
boundary-optimal plan. We discard its strict shortcuts (pairs connected
through the boundary), rescale the remaining direct part so that it is
dominated by both marginals, tile space by translated copies of the cube
using the \emph{same} realization of $\nu$, and average over the position of
the grid. This stationarization follows \citet[Section~3]{HW}, who use it to
identify the limit of the boundary cost with the optimal stationary cost
$e_\nu$. The resulting stationary subcouplings have vanishing defects and
energies converging to $e_\nu$. Since the environment is kept in the joint law,
compactness and uniqueness of the stationary optimizer give \emph{strong}
convergence to the graph of the optimal map $T_\nu$ in the original realization
(\cref{lem:stationary-graph}). Transferred back to the cube by an exact
unfolding identity, this shows that the barycentric displacement $g_L$ of the
direct edges of $\pi_L$ is close in $L^p$ to the stationary displacement
$b_\nu=x-T_\nu$, that the shortcut energy is $o(L^d)$, and that the direct-edge
costs are uniformly integrable (\cref{thm:finite-screen}).

\emph{2. Ergodic flux cancellation} (\cref{sec:cutoff}). The stationary
displacement $b_\nu$ is a stationary field, and by the ergodic theorem and the
centering condition \eqref{eq:centering} its averages over mesoscopic blocks are
small in $L^p$. A two-scale Poincar\'e inequality turns this into
smallness of $g_L\cdot\nabla\eta_L$ minus its mean in a negative Sobolev norm,
for any $C^2$ macroscopic cutoff $\eta_L$ (\cref{prop:full-cutoff}). The
argument needs no rate and no gradient structure of $g_L$, and it includes
$p=1$.

\emph{3. Boundary repair} (\cref{sec:comparison,sec:conclusion}). Following
\citet[Theorem~3.7]{HGT}, we keep the plan $\pi_L$ in the bulk and replace it,
in a boundary layer of width $\delta L$, by a transport to a multiple of
Lebesgue measure. The remaining discrepancy is a density, whose transport cost
is bounded by a negative Sobolev norm \citep[Lemma~3.6]{HGT}; it splits into
a mass correction, the flux of step~2, the shortcut energy, and Taylor
remainders controlled by uniform integrability. The layer cost is controlled
by the dyadic estimate in \cref{lem:endpoint-shell}.

The stationary transport theory we use is classical. For point processes,
existence and uniqueness of the optimal stationary coupling and its
representation by a map are due to \citet[Theorem~1.1]{HS}, and in a general
framework to \citet[Theorems~1.1--1.3]{Huesmann2016}. Since we need full
translation equivariance, real masses and the linear cost, we include in
\cref{prop:stationary} a short proof: an equivariant $n$-point exchange shows
that optimal stationary couplings are cyclically monotone, which gives the map
property for $p>1$ by the theorem of Gangbo and McCann, and for $p=1$ when $\nu$
is atomic by a two-point argument. The limit of the
boundary cost is \citet[Theorem~2.2]{HW}; we give a short self-contained proof
(\cref{prop:boundary-upper}). The finite-volume inputs taken from the
literature are the ordinary cost bound of \citet[Proposition~4.2]{HGT} and
their negative Sobolev estimate for $p>1$ \citep[Lemma~3.6]{HGT}. For the
boundary-layer estimate we give a dyadic argument adapted from
\citet[Lemma~4.5]{HGT}. The applications in \cref{sec:applications} also use the
de-Poissonization of \citet[Proposition~A.1]{CGPT}. The proof is qualitative:
it gives no rate of convergence, and it does not address $p=\infty$.

\subsection{Organization and conventions}
\Cref{sec:prelim} collects the consequences of \ref{A1}--\ref{A2}, the
properties of the marked Poisson measure, and those of the boundary cost. \Cref{sec:stationary} studies stationary couplings:
compactness, existence, uniqueness and strong graph convergence.
\Cref{sec:screening} stationarizes boundary-optimal plans, identifies the limit
of the boundary cost, and proves the strong screening theorem.
\Cref{sec:cutoff} proves the flux estimate, \cref{sec:comparison} the
deterministic comparison, and \cref{sec:conclusion} estimates the boundary
layer and proves \cref{thm:general,thm:main}. \Cref{sec:applications} derives the
consequences for semi-discrete and bipartite matching, and treats Brownian
interlacements. \Cref{app:Xu} contains a
proof of Xu's averaging identity.

Throughout, $p\ge1$ and $d\ge3$ are fixed. For a cost $c$ and finite measures
$\mu,\lambda$ of equal mass, $\operatorname{OT}_c(\mu,\lambda)$ denotes the unnormalized
optimal transport cost, and $W_p^p=\operatorname{OT}_{|x-y|^p}$. In $W_p^p$, $W^{b,p}$,
$W^{1,p'}$ and $W^{-1,p}_\#$ the letter $W$ does not refer to the marks, and the
periodic cost $T_L$ should not be confused with the optimal map $T_\nu$. Constants $C,c$ depend only on $p$, $d$ and the constants in \ref{A2} (for $\nu^W$, on the law of $W$) unless
further dependence is indicated, as in $C(\delta)$. For $p\ge1$ we let
$p'=p/(p-1)\in(1,\infty]$.

\section{Preliminaries}\label{sec:prelim}
We collect the probabilistic properties of $\nu$ used later, and we write the
boundary cost as a transport cost for a pseudometric, which gives a triangle
inequality between measures of different masses.

\subsection{Consequences of the assumptions}
\begin{lemma}\label{lem:conc}
Let $\nu$ satisfy \ref{A1}--\ref{A2}. For every $q\ge1$ and $L\ge1$,
\begin{equation}\label{eq:sigma-tails}
\begin{gathered}
\E|\Sigma_L-L^d|^q\le C_qL^{q(d+\alpha)/2},\qquad\E\Sigma_L^2\le CL^{2d},\\
\E|a_L-1|^q+\mathbb P\bigl(a_L\notin[\tfrac12,2]\bigr)\le C_qL^{-q(d-\alpha)/2},
\end{gathered}
\end{equation}
and $\E|\int f\,d\nu-\int f\,dx|^q\le C_qL^{q(d+\alpha)/2}\|f\|_\infty^q$ for every bounded Borel
$f\ge0$ supported in $\overline Q_L$. Moreover
\begin{equation}\label{eq:finite-volume-bound}
\sup_{L\ge1}L^{-d}\E U_L<\infty,\qquad\text{hence}\qquad
\sup_{L\ge1}L^{-d}\E B_L<\infty.
\end{equation}
\end{lemma}
\begin{proof}
The moment bounds are \eqref{eq:A2} with $\operatorname{diam}Q_L=\sqrt dL$ (and
$f=\mathbf1_{Q_L}$ for $\Sigma_L$). Then $\E|a_L-1|^q=L^{-dq}\E|\Sigma_L-L^d|^q$,
$\mathbb P(a_L\notin[\frac12,2])\le\mathbb P(|\Sigma_L-L^d|\ge L^d/2)\le2^qL^{-dq}\E|\Sigma_L-L^d|^q$ by
Markov's inequality, and $\E\Sigma_L^2\le2L^{2d}+2\E|\Sigma_L-L^d|^2$. Since
$\alpha<d-2$, \citet[Proposition~4.2]{HGT} applies and gives $\E U_L\le CL^d$ for large
$L$ and every $p\ge1$; for bounded $L$ we use $U_L\le d^{p/2}L^p\Sigma_L$. Finally
$B_L\le U_L$.
\end{proof}

Since $\alpha<d$, the bad event $G_L^c=\{a_L\notin[\frac12,2]\}$ has probability
$O(L^{-k})$ for every $k$; this replaces exponential bounds throughout.

\subsection{The marked Poisson measure}
\begin{lemma}\label{lem:marks}
Assume \eqref{eq:H}, let $\nu=\nu^W$ and $m_W=\E[W^2e^{t_0W/2}]<\infty$. For a bounded
measurable $f:\R^d\to\R$ with compact support, let
$Z_f=\int f\,d\nu-\int f\,dx$. Then
\begin{equation}\label{eq:marks-mgf}
\log\E e^{tZ_f}=\int\bigl(\E e^{tWf(x)}-1-tf(x)\bigr)\,dx
\le\frac{m_W}2\,t^2\int f^2dx\qquad\text{for }|t|\,\|f\|_\infty\le t_0/2,
\end{equation}
in particular $\E Z_f=0$ and $\operatorname{Var}Z_f=\E[W^2]\int f^2dx$. For every
$q\ge1$,
\begin{equation}\label{eq:marks-moments}
\|Z_f\|_{L^q(\mathbb P)}\le C_{q,W}\bigl(\|f\|_{L^2}+\|f\|_{L^\infty}\bigr),
\end{equation}
and, for every $L\ge1$,
\begin{equation}\label{eq:sigma-tails-marks}
\E|\Sigma_L-L^d|^q\le C_{q,W}L^{dq/2},\qquad
\mathbb P\bigl(a_L\notin[1/2,2]\bigr)\le2e^{-c_WL^d}.
\end{equation}
Finally, the law of $\nu$ is invariant under translations and under the
reflection $x\mapsto-x$, the restrictions of $\nu$ to disjoint Borel sets are
independent, and the law of $\nu$ is mixing, hence ergodic, under translations.
\end{lemma}
\begin{proof}
The marked process $\{(X_i,W_i)\}$ is a Poisson process on $\R^d\times[0,\infty)$
with intensity $dx\otimes\operatorname{Law}(W)$ (marking theorem), and the
exponential formula for Poisson processes \citep[see][]{LastPenrose} gives
$\log\E e^{t\int f\,d\nu}=\int(\E e^{tWf(x)}-1)\,dx$ whenever the right side is
finite; it is finite for $|t|\|f\|_\infty\le t_0$ by \eqref{eq:H}. Since
$\E W=1$, this is the identity in \eqref{eq:marks-mgf}. For the inequality,
$e^u-1-u\le\frac{u^2}2e^{|u|}$ with $u=tWf(x)$ and $|u|\le t_0W/2$. Expanding
at $t=0$ gives the mean and the variance. The bound \eqref{eq:marks-mgf},
applied to $\pm Z_f$, and Chernoff's inequality give
\[
\mathbb P(|Z_f|>u)\le2\exp\Bigl(-\min\Bigl\{\frac{u^2}{2m_W\|f\|_2^2},\frac{t_0u}{4\|f\|_\infty}\Bigr\}\Bigr),
\]
and integrating this tail gives \eqref{eq:marks-moments}. With
$f=\mathbf1_{Q_L}$ and $u=L^d/2$ we get \eqref{eq:sigma-tails-marks}. The invariance
under translations and reflection and the independence on disjoint sets are
inherited from the marked Poisson process. If $A,B$ are events determined by
the restrictions of $\nu$ to bounded sets, then $A$ and the event $B_z$ obtained by
translating the configuration by $z$ are independent for $|z|$ large, so
$\mathbb P(A\cap B_z)\to\mathbb P(A)\mathbb P(B)$; by approximation this
extends to all events, which is mixing.
\end{proof}

In particular, for every cube $Q$ with $\operatorname{diam}Q\ge1$ and every
bounded measurable $f\ge0$ on $Q$, \eqref{eq:marks-moments} gives
$\|Z_f\|_{L^q}\le C_{q,W,d}\operatorname{diam}(Q)^{d/2}\|f\|_\infty$. Thus $\nu^W$
satisfies \ref{A1}--\ref{A2} with $\alpha=0$, that is \citet[Assumption~4.1]{HGT}
with $\alpha=0$; this was observed for exponential marks in
\citet[Appendix~A.2]{Xu2026}. It is purely atomic, and its law is ergodic and
reflection invariant.

\subsection{The boundary cost as a transport distance}
Let $X_L=Q_L\sqcup\{\partial\}$, where $\partial$ is an extra point, and define
\[
d_{b,L}(x,y)=\min\bigl\{|x-y|,\bigl(\rho_L(x)^p+\rho_L(y)^p\bigr)^{1/p}\bigr\},\quad
d_{b,L}(x,\partial)=\rho_L(x),\quad d_{b,L}(\partial,\partial)=0,
\]
for $x,y\in Q_L$. Then $d_{b,L}^p=c_{b,p,L}$ on $Q_L\times Q_L$.

\begin{lemma}\label{lem:pseudometric}
$d_{b,L}$ is a pseudometric on $X_L$.
\end{lemma}
\begin{proof}
Write $\rho=\rho_L$ and $\|(s,t)\|_p=(s^p+t^p)^{1/p}$. Symmetry is clear. We
check $d(x,z)\le d(x,y)+d(y,z)$. If both terms on the right are direct, use
$|x-z|\le|x-y|+|y-z|$. If $d(x,y)=|x-y|$ and $d(y,z)=\|(\rho(y),\rho(z))\|_p$,
then, since $\rho$ is $1$-Lipschitz, Minkowski's inequality gives
$\|(\rho(x),\rho(z))\|_p\le\|(\rho(y)+|x-y|,\rho(z))\|_p\le|x-y|+\|(\rho(y),\rho(z))\|_p$;
the symmetric case is identical. If both are shortcuts, then
$\|(\rho(x),\rho(z))\|_p\le\rho(x)+\rho(z)\le d(x,y)+d(y,z)$. Triangles through
$\partial$ follow from $\|(\rho(x),\rho(y))\|_p\le\rho(x)+\rho(y)$ and from
$\rho(x)\le\min\{|x-y|+\rho(y),\|(\rho(x),\rho(y))\|_p\}$.
\end{proof}

For finite measures $\mu,\lambda$ on $Q_L$, of possibly different masses, the
\emph{boundary} (or reservoir) cost is
\begin{equation}\label{eq:reservoir}
\Wb_{Q_L}(\mu,\lambda)=\inf\Bigl\{\mathcal W(\mu+s\delta_\partial,\lambda+t\delta_\partial):
s,t\ge0,\ \mu(Q_L)+s=\lambda(Q_L)+t\Bigr\},
\end{equation}
where $\mathcal W$ is the optimal transport cost on $X_L$ with cost
$d_{b,L}^p$.

\begin{lemma}\label{lem:reservoir}
Let $\mu,\lambda,\kappa$ be finite measures on $Q_L$.
\begin{enumerate}[(i)]
\item If $\mu(Q_L)=\lambda(Q_L)$, then $\Wb_{Q_L}(\mu,\lambda)$ is the
transport cost with cost $c_{b,p,L}$; in particular
$B_L=\Wb_{Q_L}(\lambda_L,\nu_L)$.
\item $\Wb_{Q_L}$ is symmetric, and for every $\varepsilon\in(0,1]$,
$\Wb_{Q_L}(\mu,\lambda)\le(1+\varepsilon)^{p-1}\Wb_{Q_L}(\mu,\kappa)
+(1+\varepsilon^{-1})^{p-1}\Wb_{Q_L}(\kappa,\lambda)$.
\item For every $a\ge0$,
$\Wb_{Q_L}(a\,dx|_{Q_L},dx|_{Q_L})\le C_{d,p}L^{d+p}|a-1|^p$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $\gamma$ couple $\mu+s\delta_\partial$ and $\lambda+s\delta_\partial$. The
mass sent from $Q_L$ to $\partial$ and the mass sent from $\partial$ to $Q_L$ are
both equal to $\mu(Q_L)-\gamma(Q_L\times Q_L)$. Pairing them by a product
coupling, and using $\rho(x)^p+\rho(y)^p\ge c_{b,p,L}(x,y)$, gives a coupling of
$\mu$ and $\lambda$ whose $c_{b,p,L}$-cost does not exceed the cost of $\gamma$.
The reverse inequality is obtained with $s=t=0$.

(ii) Symmetry follows from the symmetry of $d_{b,L}$ and of
\eqref{eq:reservoir}. Take admissible $(s_1,t_1)$ for $(\mu,\kappa)$ and $(s_2,t_2)$ for
$(\kappa,\lambda)$, with costs within $\varepsilon'$ of the infima. Adding $s_2\delta_\partial$
to both marginals of the first problem and $t_1\delta_\partial$ to both
marginals of the second does not increase their costs (the added mass stays at
$\partial$), and produces the three measures $\mu+(s_1+s_2)\delta_\partial$,
$\kappa+(t_1+s_2)\delta_\partial$, $\lambda+(t_1+t_2)\delta_\partial$ of equal mass. By
\cref{lem:pseudometric} and the gluing lemma, $\mathcal W^{1/p}$ satisfies the
triangle inequality, and the elementary inequality
$(\alpha+\beta)^p\le(1+\varepsilon)^{p-1}\alpha^p+(1+\varepsilon^{-1})^{p-1}\beta^p$ gives
the claim after $\varepsilon'\downarrow0$.

(iii) Let $c$ be the center of $Q_L$, $\ell=a^{1/d}$ and $S(x)=c+\ell(x-c)$, so
that $S_\#(a\,dx|_{Q_L})=dx|_{S(Q_L)}$ and $|x-S(x)|\le|\ell-1|\sqrt dL/2\le|a-1|\sqrt dL/2$
for $a\le2$. If $a\ge1$, then $Q_L\subset S(Q_L)$: send $x$ to $S(x)$ when
$S(x)\in Q_L$, and to $\partial$ otherwise, at cost $\rho_L(x)^p\le|x-S(x)|^p$. If
$a<1$, then $S(Q_L)\subset Q_L$: send $x$ to $S(x)$, and supply
$dx|_{Q_L\setminus S(Q_L)}$ from $\partial$, at cost
$\rho_L(y)^p\le((1-\ell)L/2)^p$ per unit mass. In both cases the cost is at most
$C_{d,p}L^{d+p}|a-1|^p$ for $a\le2$. For $a>2$ send all of $a\,dx$ to $\partial$
and supply $dx$ from $\partial$: the cost is at most $(a+1)L^d(L/2)^p\le
C_pL^{d+p}|a-1|^p$.
\end{proof}

\begin{remark}\label{rem:reservoir-equivalence}
The cost \eqref{eq:reservoir} coincides with the boundary cost
$W^{b,p}_{Q_L}$ of \citet[(2.5)]{CGPT} and \citet[(2.1)]{HW}, defined as the
infimum of $\int|x-y|^p\,d\pi$ over measures $\pi$ on $\overline Q_L\times\overline Q_L$
whose marginals restricted to $Q_L$ are $\mu$ and $\lambda$: an edge from $x\in
Q_L$ to $\partial Q_L$ costs at least $\rho_L(x)^p$, with equality at a nearest
boundary point, an edge of $Q_L\times Q_L$ costs at least its $c_{b,p,L}$-cost,
and edges inside $\partial Q_L$ can be removed. Conversely, choosing measurably
a nearest boundary point $\bar x$ of each $x\in Q_L$, an edge $(x,\partial)$ is
realized as $(x,\bar x)$, an edge $(\partial,y)$ as $(\bar y,y)$, and a shortcut edge
$(x,y)$ as the two edges $(x,\bar x)$ and $(\bar y,y)$, at the same cost; this is
admissible since the marginals on $\partial Q_L$ are free.

Part (iii) is the estimate
\citet[Lemma~2.5, (2.7)]{CGPT}, there stated for constant densities $m,m'$ on
a bounded set in the form $\lesssim\operatorname{diam}^{p+d}|m-m'|^p/\max(m,m')^{p-1}$;
we include the short proof of the version needed here. A comparison of
balanced and unbalanced boundary costs through (ii)--(iii) is used in
\citet[Proposition~4.1]{HW} and in \citet[Proposition~A.3, (A.4)]{CGPT}.
\end{remark}

\section{Stationary couplings}\label{sec:stationary}
This section concerns transport on the whole space. We define stationary
couplings of Lebesgue measure and $\nu$ through their joint law with the
environment (\cref{subsec:invariant}), prove a compactness statement for
stationary subcouplings with small defects (\cref{lem:compactness}), and show
that the optimal stationary coupling exists, is unique and is induced by an
equivariant map, for every $p\ge1$ (\cref{prop:stationary}). Combining these
facts with convergence of the energies gives convergence to the graph of the
optimal map in $L^p$ (\cref{lem:stationary-graph}), which is the form used in
\cref{sec:screening}. In this section we only use \ref{A1}, and, for $p=1$, that
$\nu$ is purely atomic. Finiteness of $e_\nu$ is proved in
\cref{cor:stationary-lower}, by a finite-volume argument; in this section it
is assumed where needed.

\subsection{Invariant couplings and mass transport}\label{subsec:invariant}
Let $\Omega$ be the space of locally finite Borel measures on $\R^d$ with the
vague topology, a Polish space \citep{Kallenberg2017}, and let $\mathbf P$ be
the law of $\nu$ on $\Omega$. For $z\in\R^d$ let
$(\tau_z\omega)(A)=\omega(A+z)$ be the environment seen from $z$, and let
\[
\Theta_z(\omega,x,y)=(\tau_z\omega,x-z,y-z)\quad\text{on }\Omega\times\R^d\times\R^d.
\]
Let $m(d\omega,dx)=\mathbf P(d\omega)dx$ and $m'(d\omega,dy)=\mathbf P(d\omega)\omega(dy)$.
Both are invariant under $(\omega,x)\mapsto(\tau_z\omega,x-z)$, by stationarity
of $\mathbf P$ (for $m'$, substitute $y'=y-z$ and use $(\tau_z\omega)(dy')$).

\begin{definition}\label{def:invariant-couplings}
An \emph{invariant subcoupling} is a measure $\q$ on $\Omega\times\R^d\times\R^d$,
invariant under every $\Theta_z$, whose projections $\q_{\omega,x}$ and $\q_{\omega,y}$ under $(\omega,x,y)\mapsto(\omega,x)$ and
$(\omega,x,y)\mapsto(\omega,y)$ satisfy $\q_{\omega,x}\le m$ and $\q_{\omega,y}\le m'$. It is an
\emph{invariant} (or \emph{stationary}) \emph{coupling} if both are equalities. Its \emph{energy} and its \emph{defect} are
\begin{gather*}
e(\q)=\int\mathbf1_{[0,1)^d}(x)|x-y|^p\,d\q,\\
\theta(\q)=\max\bigl\{(m-\q_{\omega,x})(\Omega\times[0,1)^d),\,(m'-\q_{\omega,y})(\Omega\times[0,1)^d)\bigr\},
\end{gather*}
and $e_\nu=e_\nu(p,d)=\inf\{e(\q):\q\text{ an invariant coupling}\}$.
\end{definition}

Disintegrating with respect to $\mathbf P$ the finite measures
$\mathbf1_{x\in(-N,N)^d}\q$, whose environment marginals are at most
$(2N)^d\mathbf P$, and patching the kernels by their almost sure consistency in
$N$, we write $\q=\mathbf P(d\omega)q^\omega(dx,dy)$ with $q^\omega$ locally finite;
for an invariant coupling, $q^\omega$ is a coupling of $dx$ and $\omega$ for
$\mathbf P$-a.e.\ $\omega$, and by uniqueness of disintegrations, for each $z$,
$q^{\tau_z\omega}$ is the image of $q^\omega$ under $(x,y)\mapsto(x-z,y-z)$ for
$\mathbf P$-a.e.\ $\omega$. Conversely, a measurable family of couplings with
this equivariance defines an invariant coupling. Since the first marginal of
$q^\omega$ is $dx$, we can write $q^\omega(dx,dy)=dx\,q^\omega_x(dy)$ with $q^\omega_x$ a probability
measure on $\R^d$. We denote by $\mathcal I$ the $\sigma$-algebra of Borel sets
$A\subset\Omega$ with $\tau_zA=A$ for every $z\in\R^d$.

\begin{lemma}\label{lem:MTP}
Let $k\ge1$ and let $\mathcal M$ be a measure on $\Omega\times(\R^d)^k$
invariant under the diagonal maps $(\omega,z_1,\dots,z_k)\mapsto(\tau_z\omega,z_1-z,\dots,z_k-z)$.
For every invariant measurable $F\ge0$, the measures $A\mapsto\int\mathbf1_A(z_i)F\,d\mathcal M$
are translation invariant on $\R^d$, and
$\int\mathbf1_{[0,1)^d}(z_i)F\,d\mathcal M=\int\mathbf1_{[0,1)^d}(z_j)F\,d\mathcal M$
for all $i,j$.
\end{lemma}
\begin{proof}
Translation invariance is the invariance of $\mathcal M$ applied to
$\mathbf1_A(z_i)F$. For the second claim decompose
$\mathbf1_{[0,1)^d}(z_i)=\sum_{\ell\in\mathbb Z^d}\mathbf1_{[0,1)^d}(z_i)\mathbf1_{\ell+[0,1)^d}(z_j)$
and apply the invariance with $z=-\ell$ to the $\ell$th term, which becomes
$\int\mathbf1_{-\ell+[0,1)^d}(z_i)\mathbf1_{[0,1)^d}(z_j)F\,d\mathcal M$; summing over $\ell$
gives the claim.
\end{proof}

For an invariant subcoupling with $e(\q)<\infty$, \cref{lem:MTP} shows that
$\int\mathbf1_\Lambda(x)|x-y|^p\,d\q=\int\mathbf1_\Lambda(y)|x-y|^p\,d\q=e(\q)|\Lambda|$
for bounded Borel $\Lambda$, and that the defect measures
$(m-\q_{\omega,x})(\Omega\times\cdot)$ and $(m'-\q_{\omega,y})(\Omega\times\cdot)$ are
multiples of Lebesgue measure, with densities at most $\theta(\q)$.

\subsection{Compactness}
For an open bounded $\Lambda\subset\R^d$ we regard $\mathbf1_{x\in\Lambda}\q$ as a
finite measure on the Polish space $\Omega\times\overline\Lambda\times\R^d$ with the
narrow topology. We say that $\q_n\to\q$ \emph{locally} if this holds for every
open cube $\Lambda$. The environment coordinate is never resampled: all
measures have environment marginal dominated by $\mathbf P$.

\begin{lemma}\label{lem:compactness}
Let $\q_n$ be invariant subcouplings with $\theta(\q_n)\to0$ and
$\sup_ne(\q_n)=E_0<\infty$. Every subsequence has a further subsequence
converging locally to an invariant coupling $\q$, and $e(\q)\le\liminf e(\q_n)$
along it. Moreover, for every bounded Borel $\Lambda$ and $R>0$,
\begin{equation}\label{eq:outgoing-tail}
\q_n\{x\in\Lambda,\ |x-y|>R\}+\q_n\{y\in\Lambda,\ |x-y|>R\}\le2|\Lambda|E_0R^{-p}.
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1: tightness.} Fix an open cube $\Lambda$. The $(\omega,x)$-marginal of
$\mathbf1_{x\in\Lambda}\q_n$ is dominated by the finite measure
$\mathbf P\otimes\mathbf1_\Lambda dx$, which is tight. By \cref{lem:MTP}, applied to $\mathbf1_{|x-y|>R}|x-y|^p$ with the
indicator of $\Lambda$ placed on either coordinate, each term in
\eqref{eq:outgoing-tail} is at most $|\Lambda|E_0R^{-p}$. Since $x$ is bounded, this controls the escape of $y$, and the restrictions are
uniformly tight. Prokhorov's theorem and a diagonal argument over an
exhaustion by cubes give a locally convergent subsequence. The limit $\q$ is a
measure on $\Omega\times\R^d\times\R^d$; source domination ensures that it does not
charge $\Omega\times\partial\Lambda\times\R^d$, so the restrictions are consistent.
For test functions with unbounded $y$-support we first cut off $\{|x-y|>R\}$;
by \eqref{eq:outgoing-tail} the error is $O_\Lambda(R^{-p})$ uniformly in $n$.

\emph{Step 2: source marginal.} The source marginals satisfy
$0\le\q_{n,\omega,x}\le m$ and, for every cube $\Lambda$,
\begin{equation}\label{eq:source-tv}
(m-\q_{n,\omega,x})(\Omega\times\Lambda)\le\theta(\q_n)|\Lambda|\to0.
\end{equation}
This total variation convergence identifies the source marginal of $\q$ as $m$;
it is used again in the proof of \cref{lem:stationary-graph}.

\emph{Step 3: target marginal.} Similarly $0\le\q_{n,\omega,y}\le m'$ and
$(m'-\q_{n,\omega,y})(\Omega\times\Lambda)\le\theta(\q_n)|\Lambda|$. To pass to the limit under
$(\omega,x,y)\mapsto(\omega,y)$ we must exclude mass with $y\in\Lambda$ and $x$ far
away; this is controlled by the second term in \eqref{eq:outgoing-tail},
which is where the invariance (mass transport) enters. The remaining edges start in the bounded $R$-neighbourhood of $\Lambda$, where
local convergence applies. Testing with bounded continuous functions of
$(\omega,y)$ supported in $\{y\in\Lambda\}$, multiplied by a continuous cutoff in
$|x-y|/R$, and letting $n\to\infty$ and then $R\to\infty$, we find that the
target marginal of $\q$ is $m'$.

\emph{Step 4: invariance and lower semicontinuity.} Invariance under each
$\Theta_z$ passes to local limits, by testing against bounded continuous
functions with bounded $x$-support, which determine the restrictions
$\mathbf1_{x\in\Lambda}\q$; this class is preserved by $\Theta_z$, which is continuous
because $(z,\omega)\mapsto\tau_z\omega$ is. ($\Omega$ is not locally compact, so compactly
supported test functions would not suffice.) Hence $\q$ is an invariant coupling.
Since $(x,y)\mapsto|x-y|^p\wedge M$ is continuous and bounded, and $\partial[0,1)^d$
is not charged, $\int\mathbf1_{[0,1)^d}(x)(|x-y|^p\wedge M)\,d\q
=\lim_n\int\mathbf1_{[0,1)^d}(x)(|x-y|^p\wedge M)\,d\q_n\le\liminf_ne(\q_n)$, and
monotone convergence in $M$ gives the lower semicontinuity.
\end{proof}

\subsection{Existence, uniqueness and structure of the optimizer}
\begin{proposition}\label{prop:stationary}
Assume \ref{A1} and $e_\nu<\infty$, and if $p=1$ assume that $\nu$ is almost surely
purely atomic. Then:
\begin{enumerate}[(i)]
\item an optimal invariant coupling exists;
\item every optimal invariant coupling $\q=\mathbf P(d\omega)q^\omega$ is
induced by a map: for $\mathbf P$-a.e.\ $\omega$, $q^\omega_x$ is a Dirac mass for
a.e.\ $x$;
\item the optimal invariant coupling is unique, $\q_\nu=\mathbf P(d\omega)dx\,\delta_{T_\nu(\omega,x)}(dy)$,
and $T_\nu$ can be chosen jointly measurable and exactly equivariant:
$T_\nu(\omega,x)=x-\beta_\nu(\tau_x\omega)$ for a measurable $\beta_\nu:\Omega\to\R^d$;
\item the displacement $b_\nu(\omega,x)=x-T_\nu(\omega,x)=\beta_\nu(\tau_x\omega)$ satisfies
$\E|\beta_\nu|^p=e_\nu$, and $h^{-d}\int_{[0,h)^d}b_\nu(\omega,x)\,dx\to\E[\beta_\nu\mid\mathcal I]$ almost
surely and in $L^p$ as $h\to\infty$ along the reals; in particular, under
\eqref{eq:centering},
\begin{equation}\label{eq:stationary-mean-zero}
\mathcal A_p(h):=\E\Bigl|h^{-d}\int_{[0,h)^d}b_\nu(\omega,x)\,dx\Bigr|^p\to0\qquad(h\to\infty);
\end{equation}
\item $e_\nu>0$ unless $\nu$ is almost surely Lebesgue measure.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Take invariant couplings with $e(\q_n)\to e_\nu$ and apply
\cref{lem:compactness} (with $\theta(\q_n)=0$).

(ii) \emph{Step 1: cyclical monotonicity.} Let $\q$ be optimal and
$c(x,y)=|x-y|^p$. For $n\ge2$ let
\[
\Delta_n=\sum_{i=1}^nc(x_i,y_i)-\sum_{i=1}^nc(x_i,y_{i+1})\qquad(y_{n+1}=y_1)
\]
on $(\R^d\times\R^d)^n$. We show that for $\mathbf P$-a.e.\ $\omega$, $\Delta_n\le0$ holds
$(q^\omega)^{\otimes n}$-a.e., for every $n$. If not, there are $n$ and $R\in\mathbb N$ such that,
with $\mathsf B=\{\Delta_n>0,\ |x_i-x_1|<R\ \forall i\}$, the measure
$\gamma^\omega=s\,(q^\omega)^{\otimes n}|_{\mathsf B}$, with $s=(n|B_{2R}|^{n-1})^{-1}$, is nonzero with
positive probability; it depends measurably on $\omega$. Let $\gamma^\omega_i$ be its image
under $(x_j,y_j)_j\mapsto(x_i,y_i)$ and $\gamma^\omega_{i,i+1}$ its image under
$(x_j,y_j)_j\mapsto(x_i,y_{i+1})$. On $\mathsf B$ all source points lie in $B_{2R}(x_i)$, and
$q^\omega(\{x'\in A\})=|A|$, so $\gamma^\omega_i\le s|B_{2R}|^{n-1}q^\omega=q^\omega/n$ setwise. Hence
\[
\tilde q^\omega=q^\omega-\sum_{i=1}^n\gamma^\omega_i+\sum_{i=1}^n\gamma^\omega_{i,i+1}\ge0,
\]
and $\tilde q^\omega$ has the same marginals as $q^\omega$, since $\gamma^\omega_{i,i+1}$ has the
$x$-marginal of $\gamma^\omega_i$ and the $y$-marginal of $\gamma^\omega_{i+1}$. As $\mathsf B$ depends
only on differences of coordinates and $\mathbf P(d\omega)(q^\omega)^{\otimes n}$ is invariant
under the diagonal maps, $\tilde\q=\mathbf P(d\omega)\tilde q^\omega$ is an invariant coupling.
All energy terms are finite: on $\mathsf B$,
$c(x_i,y_{i+1})\le2^{p-1}((2R)^p+c(x_{i+1},y_{i+1}))$, and by \cref{lem:MTP} the
integrals of $\mathbf1_{[0,1)^d}(x_i)c(x_j,y_j)$ against $(q^\omega)^{\otimes n}|_{\mathsf B}$ are at most
$|B_{2R}|^{n-1}e(\q)$. Moving each indicator $\mathbf1_{[0,1)^d}(x_i)$ onto $x_1$ by
\cref{lem:MTP}, term by term, gives
\[
e(\tilde\q)-e(\q)=-\E\int\mathbf1_{[0,1)^d}(x_1)\,\Delta_n\,d\gamma^\omega<0;
\]
the strict inequality holds because $A\mapsto\E\int\mathbf1_A(x_1)\Delta_n\,d\gamma^\omega$ is a
locally finite invariant measure, hence a multiple of Lebesgue measure, and it
is nonzero. This contradicts optimality. Since $n$ and $R$ range over
countable sets, Step~1 is proved.

\emph{Step 2: the case $p>1$.} Fix $\omega$ in the full-probability event of
Step~1 for which $q^\omega$ couples $dx$ and $\omega$, and fix $r,K\in\mathbb N$. Let
$\pi=\mathbf1_{\{|x|<r,\ |x-y|\le K\}}q^\omega$, a finite measure with bounded support whose
first marginal is at most $dx$. Since $\pi\le q^\omega$, Step~1 gives $\Delta_n\le0$
$\pi^{\otimes n}$-a.e. As $\{\Delta_n>0\}$ is open, an $n$-tuple of points of $\operatorname{supp}\pi$ with
$\Delta_n>0$ would have a neighbourhood of positive $\pi^{\otimes n}$-measure in $\{\Delta_n>0\}$.
Hence $\operatorname{supp}\pi$ is $c$-cyclically monotone (cyclic permutations suffice, since
every permutation is a product of disjoint cycles), and $\pi$ is optimal
between its marginals \citep[Chapter~5]{Villani2009}. Since $c(x,y)=h(x-y)$ with
$h=|\cdot|^p$ strictly convex and superlinear, and the first marginal of $\pi$ is
absolutely continuous, $\pi$ is induced by a map, by the theorem of
\citet{GangboMcCann1996} \citep[see also][Chapter~10]{Villani2009}. By uniqueness of
disintegrations, $q^\omega_x|_{\overline B_K(x)}$ is a multiple of a Dirac mass for a.e.\
$x$ with $|x|<r$. If $q^\omega_x$ charged two distinct points, both would lie in
$\overline B_K(x)$ for $K$ large. Letting $K,r\to\infty$ along the integers, $q^\omega_x$
is a Dirac mass for a.e.\ $x$.

\emph{Step 3: the case $p=1$.} Let $\omega$ be as in Step~2 and purely atomic.
Since $q^\omega(\R^d\times N)=\omega(N)=0$ for the complement $N$ of the countable set of
atoms, $q^\omega_x$ is carried by the atoms for a.e.\ $x$. For distinct atoms
$y_i\ne y_j$ let $h_k(x)=q^\omega_x(\{y_k\})$, $S_k=\{h_k>0\}$ and
$f(x)=c(x,y_i)-c(x,y_j)$. The restriction of $q^\omega\otimes q^\omega$ to
$\{y=y_i,y'=y_j\}$ is $h_i(x)dx\,h_j(x')dx'$, and $\Delta_2\le0$ there means
$f(x)\le f(x')$. Hence $f\le t:=\operatorname{ess\,inf}_{S_j}f$ a.e.\ on $S_i$ and
$f\ge s:=\operatorname{ess\,sup}_{S_i}f$ a.e.\ on $S_j$, while $f\le s$ a.e.\ on $S_i$
and $f\ge t$ a.e.\ on $S_j$. Thus $f=s=t$ a.e.\ on $S_i\cap S_j$. The function
$f$ is real analytic on the connected open set $\R^d\setminus\{y_i,y_j\}$ ($d\ge2$),
and is not constant there, since by continuity it takes values close to
$f(y_i)<0$ and to $f(y_j)>0$. The zero set of a real-analytic function that does
not vanish identically on a connected open set has Lebesgue measure zero
\citep{Mityagin2020}; applied to $f-s$, this gives $|S_i\cap S_j|=0$. Since there are
countably many pairs of atoms, $q^\omega_x$ is a Dirac mass for a.e.\ $x$. (This
argument works for every $p\ge1$ when $\nu$ is atomic.)

(iii) If $\q,\q'$ are optimal, so is $(\q+\q')/2$, which by (ii) is induced by a
map; since the average of two probability measures is a Dirac mass only if
both are equal to it, $q^\omega_x=q'^\omega_x$ for a.e.\ $(\omega,x)$. Let $T_\nu(\omega,x)$ be
the barycenter of $q^\omega_x$ where it exists (and $x$ otherwise), a measurable
map with $q^\omega_x=\delta_{T_\nu(\omega,x)}$ for a.e.\ $(\omega,x)$, and $b(\omega,x)=x-T_\nu(\omega,x)$.
Invariance of $\q_\nu$ gives, for each $z$, $b(\tau_z\omega,x-z)=b(\omega,x)$ for
$m$-a.e.\ $(\omega,x)$. Put $\tilde b(\omega,x)=b(\tau_{-x}\omega,x)$. Then, for each $z$,
$\tilde b(\omega,x+z)=\tilde b(\omega,x)$ for $m$-a.e.\ $(\omega,x)$ (the map
$(\omega,x)\mapsto(\tau_{-x}\omega,x)$ preserves $m$). By Fubini, for a.e.\ $\omega$ the
function $\tilde b(\omega,\cdot)$ is a.e.\ equal to a constant $\beta_\nu(\omega)$, which
can be chosen measurably (for instance as $\int_{[0,1)^d}\tilde b(\omega,x)\,dx$,
since $\tilde b(\omega,\cdot)\in L^p_{\rm loc}$ a.s.: $\E\int_{[0,1)^d+k}|\tilde b|^p\,dx=e_\nu$ for every $k\in\mathbb Z^d$, by invariance of $\q$). Then $b(\omega,x)=\beta_\nu(\tau_x\omega)$
for $m$-a.e.\ $(\omega,x)$, and we redefine $T_\nu(\omega,x)=x-\beta_\nu(\tau_x\omega)$, which
satisfies $T_\nu(\tau_z\omega,x-z)=T_\nu(\omega,x)-z$ for all $\omega,x,z$.

(iv) $\E|\beta_\nu|^p=\E\int_{[0,1)^d}|b_\nu|^pdx=e_\nu$ by stationarity. The map
$(\omega,x)\mapsto\beta_\nu(\tau_x\omega)$ is jointly measurable since the action is continuous,
and $\beta_\nu\in L^p(\mathbf P)$. The multiparameter ergodic theorem for the
continuous-parameter action of $\R^d$ and the regular family of cubes
$[0,h)^d$, $h\in(0,\infty)$ \citep[see][]{Krengel1985}, gives
$h^{-d}\int_{[0,h)^d}\beta_\nu(\tau_x\omega)\,dx\to\E[\beta_\nu\mid\mathcal I]$ almost surely and in $L^1$.
The $p$th powers of these averages are bounded by the averages of $|\beta_\nu|^p$,
which converge in $L^1$ and are therefore uniformly integrable; hence the
convergence holds in $L^p$, and \eqref{eq:stationary-mean-zero} follows under
\eqref{eq:centering}. (The $\sigma$-algebra $\mathcal I$ is the one of the action of
$\R^d$; for the action of $\mathbb Z^d$ it may be larger.)

(v) If $e_\nu=0$, an optimal invariant coupling is concentrated on $\{y=x\}$, so
its second marginal $\omega$ equals its first marginal $dx$ for $\mathbf P$-a.e.\ $\omega$.
\end{proof}

\begin{proposition}\label{prop:centering}
Under the assumptions of \cref{prop:stationary}, the centering condition
\eqref{eq:centering} holds in each of the following cases:
\begin{enumerate}[(a)]
\item $p=2$;
\item the law of $\nu$ is ergodic under translations and invariant under the
reflection $x\mapsto-x$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Let $A\in\mathcal I$ and $v\in\R^d$, and put $T_{v,A}(\omega,x)=T_\nu(\omega,x-\mathbf1_A(\omega)v)$.
Since $\mathbf1_A(\tau_z\omega)=\mathbf1_A(\omega)$, $T_{v,A}$ is exactly equivariant, and
$(T_{v,A})_\#dx=(T_\nu)_\#dx=\omega$ because translations preserve $dx$. So
$(\mathrm{id},T_{v,A})_\#dx$ defines an invariant coupling. Its displacement is
$\mathbf1_Av+\beta_\nu(\tau_{x-\mathbf1_Av}\omega)$, and since $\E[\mathbf1_Af(\tau_y\omega)]=\E[\mathbf1_Af]$ for $A\in\mathcal I$,
its energy is $\E[\mathbf1_A|v+\beta_\nu|^2]+\E[\mathbf1_{A^c}|\beta_\nu|^2]$. Optimality of $T_\nu$ gives
$2v\cdot\E[\mathbf1_A\beta_\nu]+|v|^2\mathbf P(A)\ge0$ for every $v$, hence $\E[\mathbf1_A\beta_\nu]=0$.

(b) Let $\mathcal R$ be the reflection $x\mapsto-x$, acting also on $\Omega$. The image of
$\q_\nu$ under $(\omega,x,y)\mapsto(\mathcal R\omega,-x,-y)$ is an invariant coupling (the law of $\nu$
is reflection invariant, and $\Theta_z$ is conjugated to $\Theta_{-z}$) with the same
energy, since $\int\mathbf1_{(-1,0]^d}(x)|x-y|^p\,d\q_\nu=e_\nu$. By uniqueness it equals $\q_\nu$,
so $b_\nu(\mathcal R\omega,-x)=-b_\nu(\omega,x)$ a.e. Hence, using the reflection invariance
of $\mathbf P$ and then stationarity,
$\E\int_{[0,1)^d}b_\nu\,dx=-\E\int_{(-1,0]^d}b_\nu\,dx=-\E\int_{[0,1)^d}b_\nu\,dx$, so $\E\beta_\nu=0$. By
ergodicity, $\E[\beta_\nu\mid\mathcal I]=\E\beta_\nu=0$.
\end{proof}

For $p\ne2$, the variation in (a) only gives $\E[\mathbf1_A|\beta_\nu|^{p-2}\beta_\nu]=0$, which does
not imply \eqref{eq:centering}.

\begin{remark}\label{rem:stationary-literature}
\Cref{prop:stationary} is a version, adapted to our setting, of known results.
For an equivariant integer-valued point process and a cost $\vartheta(|x-y|)$
with $\vartheta$ continuous and strictly increasing, which includes the linear cost,
\citetn[Theorem~1.1]{HS} prove existence and uniqueness of the optimal coupling
of Lebesgue measure and the point process, and its representation by a factor
map; finiteness of the cost for the Poisson process, for every $p>0$ when
$d\ge3$, is \citet[Corollary~1.4]{HS}. For general equivariant random measures
on a manifold with a cocompact group of isometries,
\citetn[Theorems~1.1--1.3]{Huesmann2016} prove existence, uniqueness,
representation by a map and approximation by optimal semicouplings on bounded
sets, under the standing assumption that the Monge problem between a compactly
supported absolutely continuous measure and an arbitrary compactly supported
measure has a unique solution induced by a map
\citep[Section~2.10]{Huesmann2016}. For $p>1$ this holds for Euclidean power
costs; for finitely many atoms with arbitrary positive masses it holds for every
continuous strictly increasing $\vartheta$, in particular for $p=1$
\citep[Lemma~3.2]{Huesmann2016}, which is \citet[Lemma~6.1]{HS}. These works use
equivariance with respect to a lattice (or a discrete group), and
\citetn{HS} require integer masses. We include the short proof above because
we need real masses, full translation invariance and the joint-law
formulation of \cref{def:invariant-couplings}. For $p=1$ and diffuse $\nu$ the
Monge problem need not have a unique solution, and we do not know whether the
optimal stationary coupling is unique. Finiteness of $e_\nu$ is proved in
\cref{cor:stationary-lower}.
\end{remark}

\subsection{Strong convergence to the optimal graph}
The next lemma is the rigidity statement behind the strong screening of
\cref{sec:screening}: invariant subcouplings with vanishing defects and
asymptotically optimal energy converge to the graph of $T_\nu$ \emph{in the
original environment}. Keeping the environment coordinate in the joint law is
essential, since convergence in law of the edges alone could not be compared
with $T_\nu(\omega,x)$.

The passage from vague convergence of couplings to convergence in measure of
the transport maps is \citet[Lemma~4.7]{HS}, and for $p=2$ the vague convergence
of stationarized optimizers of the finite-volume problems to the stationary
optimizer is \citet[Corollary~1.3]{HW};
the version below keeps the environment and upgrades to $L^p$ convergence
using the convergence of the energies.

\begin{lemma}\label{lem:stationary-graph}
Assume $e_\nu<\infty$. Let $\q_n$ be invariant subcouplings with
$\theta(\q_n)\to0$, $\sup_ne(\q_n)<\infty$ and $\limsup_ne(\q_n)\le e_\nu$. Then,
with the unique optimal invariant coupling
$\q_\nu=\mathbf P(d\omega)dx\,\delta_{T_\nu(\omega,x)}(dy)$ of \cref{prop:stationary},
\begin{equation}\label{eq:strong-graph-convergence}
e(\q_n)\to e_\nu,\qquad
\int\mathbf1_{[0,1)^d}(x)|y-T_\nu(\omega,x)|^p\,d\q_n\to0.
\end{equation}
\end{lemma}
\begin{proof}
By \cref{lem:compactness}, every subsequence of $(\q_n)$ has a locally
convergent further subsequence, and every local limit point $\q$ is an invariant coupling with $e(\q)\le e_\nu$, hence optimal,
hence $\q=\q_\nu$. So the whole sequence converges locally to $\q_\nu$, and along a
subsequence realizing $\liminf e(\q_n)$ we get $e_\nu\le\liminf e(\q_n)\le\limsup e(\q_n)\le e_\nu$,
so $e(\q_n)\to e_\nu$. Fix $\Lambda=(0,1)^d$ and $m_\Lambda=\mathbf P\otimes\mathbf1_\Lambda dx$.
Given $\varepsilon>0$, Lusin's theorem gives a compact $\mathcal K_\varepsilon\subset\Omega\times\Lambda$
with $m_\Lambda(\mathcal K_\varepsilon^c)<\varepsilon$ on which $T_\nu$ is continuous; by Tietze's
theorem there is a bounded continuous $f$ on $\Omega\times\overline\Lambda$ equal to $T_\nu$ on
$\mathcal K_\varepsilon$. By source domination the $\q_n$-mass of
$\{(\omega,x)\notin\mathcal K_\varepsilon\}$ is less than $\varepsilon$. Testing local
convergence with $1\wedge(|y-f(\omega,x)|/s)$, whose integral against $\q_\nu$ is at
most $\varepsilon$, gives
$\limsup_n\q_n\{x\in\Lambda,\ |y-T_\nu(\omega,x)|>s\}\le2\varepsilon$ for every $s>0$:
convergence in measure to the graph of $T_\nu$, in the original environment.
For the upgrade to $L^p$, local convergence gives
$\int_{x\in\Lambda}(|x-y|^p\wedge M)\,d\q_n\to\int_{x\in\Lambda}(|x-y|^p\wedge M)\,d\q_\nu$ while
the full integrals converge to $e_\nu$; hence
$\lim_{M\to\infty}\limsup_n\int_{x\in\Lambda}(|x-y|^p-M)_+\,d\q_n=0$, i.e.\ $|x-y|^p$ is
uniformly integrable with respect to $\mathbf1_{x\in\Lambda}\q_n$. By source
domination, $\int_{x\in\Lambda}|x-T_\nu|^p\mathbf1_{\{|x-T_\nu|^p>M\}}\,d\q_n\le
\int|x-T_\nu|^p\mathbf1_{\{|x-T_\nu|^p>M\}}\,dm_\Lambda$, which tends to zero as $M\to\infty$.
Thus $G=|y-T_\nu|^p\le2^{p-1}(|y-x|^p+|x-T_\nu|^p)$ is uniformly integrable with
respect to $\mathbf1_{x\in\Lambda}\q_n$. Since these measures have mass at most one,
$\int_{x\in\Lambda}G\,d\q_n\le s^p+M\,\q_n\{x\in\Lambda,\ G>s^p\}+\int_{x\in\Lambda}G\mathbf1_{\{G>M\}}\,d\q_n$.
For fixed $s$ and $M$, $\q_n\{x\in\Lambda,\ G>s^p\}=\q_n\{x\in\Lambda,\ |y-T_\nu|>s\}\to0$ by the
convergence in measure just proved, so
$\limsup_n\int_{x\in\Lambda}G\,d\q_n\le s^p+\sup_n\int_{x\in\Lambda}G\mathbf1_{\{G>M\}}\,d\q_n$;
letting $M\to\infty$, then $s\to0$ gives \eqref{eq:strong-graph-convergence}.
\end{proof}

\section{Stationarization of boundary optimizers and strong screening}\label{sec:screening}
We now return to the cube. The direct part of a boundary-optimal plan is turned
into a stationary subcoupling by tiling space with copies of the cube in the
same environment. This gives the lower bound $e_\nu\le\liminf L^{-d}\E B_L$; the
matching upper bound is obtained by cutting the edges of the stationary optimizer at the boundary.
\Cref{lem:stationary-graph} then shows that the direct edges of boundary-optimal
plans are close to the optimal stationary map.

From now on, $\nu$ satisfies \ref{A1}--\ref{A2}, and if $p=1$ it is almost surely
purely atomic, so that \cref{prop:stationary} applies once $e_\nu<\infty$ is known
(\cref{cor:stationary-lower}). The centering condition \eqref{eq:centering} is used
only in \cref{sec:cutoff} and in \cref{prop:pgt1-gap}.

\subsection{The direct-edge displacement field}\label{sec:setup}
Select, measurably in $\nu_L$, a $c_{b,p,L}$-optimal coupling $\pi_L$ of $\lambda_L$
and $\nu_L$ (zero on $\{\Sigma_L=0\}$); this is possible since $c_{b,p,L}$ is
continuous on $\overline Q_L^2$ \citep[Corollary~5.22]{Villani2009}, applied to the
probability measures $\lambda_L/\Sigma_L$ and $\nu_L/\Sigma_L$ on $\overline Q_L$ (an optimal
plan does not charge $\partial Q_L$, since $\lambda_L$ does not). All the
objects below are then jointly measurable in the environment and the space
variables (for instance $(c,\omega)\mapsto\tau_c\omega$ is continuous), which justifies the
uses of Fubini's theorem. On
$\{\Sigma_L>0\}$, disintegrate
\begin{equation}\label{eq:disint}
\pi_L(dx,dy)=a_Ldx\,\pi_{L,x}(dy).
\end{equation}
Pairs for which the two branches of $c_{b,p,L}$ coincide are assigned to the
direct region:
\begin{equation}\label{eq:branches}
\mathsf D_L=\{(x,y):|x-y|^p\le\rho_L(x)^p+\rho_L(y)^p\},\qquad
\mathsf S_L=Q_L^2\setminus\mathsf D_L,
\end{equation}
and we write $\mathsf D_{L,x}=\{y:(x,y)\in\mathsf D_L\}$, $\mathsf S_{L,x}=\{y:(x,y)\in\mathsf S_L\}$.
The pairs in $\mathsf S_L$ are the strict shortcuts. The shortcut energy, the
shortcut mass, the direct fraction and the barycentric displacement of the
direct edges are
\begin{align}
K_L&=\int_{\mathsf S_L}(\rho_L(x)^p+\rho_L(y)^p)\,d\pi_L,\qquad M_L^b=\pi_L(\mathsf S_L),\label{eq:shortcut-energy-def}\\
w_L(x)&=\pi_{L,x}(\mathsf D_{L,x}),\qquad
g_L(x)=\int_{\mathsf D_{L,x}}(x-y)\,\pi_{L,x}(dy),\label{eq:barycentric-field}
\end{align}
with $g_L=w_L=0$ on $\{\Sigma_L=0\}$. By Jensen's inequality,
\begin{equation}\label{eq:g-uniformbound}
|g_L(x)|\le\sqrt dL,\qquad
\int_{Q_L}|g_L|^pdx\le a_L^{-1}\int_{\mathsf D_L}|x-y|^pd\pi_L.
\end{equation}

\subsection{Clipping and stationarization}\label{sec:stationarization}
Fix $L>1$ and put
\[
\alpha_L=\begin{cases}\min(1,a_L^{-1})&\Sigma_L>0,\\1&\Sigma_L=0.\end{cases}
\]
The plan $\alpha_L\mathbf1_{\mathsf D_L}\pi_L$ has first marginal at most $dx|_{Q_L}$ and
second marginal at most $\nu_L$. Since $L^d-\alpha_L\Sigma_L=(L^d-\Sigma_L)_+$ and
$\Sigma_L-\alpha_L\Sigma_L=(\Sigma_L-L^d)_+$, the source and target masses missing from
it are
\begin{equation}\label{eq:one-cell-deficits}
\Delta_x=(L^d-\Sigma_L)_++\alpha_LM^b_L,\qquad
\Delta_y=(\Sigma_L-L^d)_++\alpha_LM^b_L.
\end{equation}
If $\rho_L(x)\le R$, the source density of $\alpha_L\pi_L$ is at most one, and if
$\rho_L(x)>R$, every shortcut leaving $x$ costs more than $R^p$. Hence
\begin{equation}\label{eq:shortcut-mass-bound}
\alpha_LM^b_L\le2dRL^{d-1}+R^{-p}B_L.
\end{equation}

\begin{lemma}\label{lem:clipped-stationary}
There is an invariant subcoupling $\q_L$ such that, for every nonnegative
measurable $F$ on $\Omega\times\R^d\times\R^d$ invariant under all $\Theta_z$,
\begin{equation}\label{eq:unfolding}
\int\mathbf1_{[0,1)^d}(x)F\,d\q_L
=L^{-d}\E\Bigl[\alpha_L\int_{\mathsf D_L}F(\nu,x,y)\,d\pi_L(x,y)\Bigr].
\end{equation}
In particular $e(\q_L)=L^{-d}\E[\alpha_L\int_{\mathsf D_L}|x-y|^pd\pi_L]$,
\begin{equation}\label{eq:clipping-energy-identity}
L^{-d}\E B_L-e(\q_L)=L^{-d}\E\Bigl[K_L+(1-\alpha_L)\int_{\mathsf D_L}|x-y|^p\,d\pi_L\Bigr]\ge0,
\end{equation}
and, for every $R\ge1$,
\begin{equation}\label{eq:deficit-bound}
\theta(\q_L)\le L^{-d}\E|\Sigma_L-L^d|+2d\frac RL+\frac{\E B_L}{L^dR^p}.
\end{equation}
\end{lemma}
\begin{proof}
For a measure $\omega\in\Omega$ let $P_L(\omega)$ denote the plan
$\alpha_L\mathbf1_{\mathsf D_L}\pi_L$ computed from $\omega|_{Q_L}$. For $\varsigma\in[0,L)^d$,
let $q^\omega_{L,\varsigma}$ be the sum over $k\in\mathbb Z^d$ of the images of
$P_L(\tau_{\varsigma+Lk}\omega)$ under $(x,y)\mapsto(x+\varsigma+Lk,y+\varsigma+Lk)$: on each cell
$\varsigma+Lk+Q_L$ we apply the clipped optimizer to the restriction of the
\emph{same} environment to that cell, in local coordinates. Put
$q^\omega_L=L^{-d}\int_{[0,L)^d}q^\omega_{L,\varsigma}\,d\varsigma$ and $\q_L=\mathbf P(d\omega)q^\omega_L$. The
marginal bounds hold for each $\varsigma$, hence after averaging. Since
$\tau_{\varsigma+Lk}\tau_z=\tau_{\varsigma+z+Lk}$, the kernel for $\tau_z\omega$ with offset $\varsigma$ is
the translate by $-z$ of the kernel for $\omega$ with offset $\varsigma+z$; as
$q^\omega_{L,\varsigma}$ is $L$-periodic in $\varsigma$, averaging gives exact equivariance of
$q_L^\omega$, so $\q_L$ is invariant.

For invariant $F\ge0$, $F(\omega,x'+c,y'+c)=F(\tau_c\omega,x',y')$, so
\[
\int\mathbf1_{[0,1)^d}(x)F\,d\q_L=L^{-d}\int_{\R^d}dc\;\E\int\mathbf1_{[0,1)^d}(x'+c)F(\tau_c\omega,x',y')\,dP_L(\tau_c\omega)(x',y'),
\]
where we combined $\int_{[0,L)^d}d\varsigma$ and $\sum_k$ into $\int_{\R^d}dc$. By
stationarity we may replace $\tau_c\omega$ by $\omega$, and then
$\int_{\R^d}\mathbf1_{[0,1)^d}(x'+c)\,dc=1$ gives \eqref{eq:unfolding}. With
$F=|x-y|^p$ we get the expression for $e(\q_L)$, and splitting
$B_L=\int_{\mathsf D_L}|x-y|^pd\pi_L+K_L$ gives \eqref{eq:clipping-energy-identity}.
With $F=1$, the retained source intensity is $L^{-d}\E[\alpha_L(\Sigma_L-M^b_L)]$, so the
source defect is $L^{-d}\E\Delta_x$. By \cref{lem:MTP} with $F=1$, the retained
target intensity is the same, and since $\E\nu([0,1)^d)=1$ the target defect
equals the source defect (equivalently, $\E\Delta_x=\E\Delta_y$ because
$\E\Sigma_L=L^d$). Now \eqref{eq:one-cell-deficits} and \eqref{eq:shortcut-mass-bound}
give \eqref{eq:deficit-bound}.
\end{proof}

By \eqref{eq:sigma-tails}, \eqref{eq:finite-volume-bound} and the choice
$R=L^{1/(p+1)}$,
\begin{equation}\label{eq:deficit-decay}
\theta(\q_L)\le C\bigl(L^{(\alpha-d)/2}+L^{-p/(p+1)}\bigr)\to0.
\end{equation}

\begin{corollary}\label{cor:stationary-lower}
$e_\nu\le\liminf_{L\to\infty}L^{-d}\E B_L<\infty$. Consequently the conclusions
of \cref{prop:stationary} hold.
\end{corollary}
\begin{proof}
By \eqref{eq:clipping-energy-identity} and \eqref{eq:finite-volume-bound},
$\sup_Le(\q_L)<\infty$, and $\theta(\q_L)\to0$ by \eqref{eq:deficit-decay}. Along a
sequence realizing the lower limit of $L^{-d}\E B_L$,
\cref{lem:compactness} gives an invariant coupling $\q$ with
$e_\nu\le e(\q)\le\liminf e(\q_L)\le\liminf L^{-d}\E B_L$.
\end{proof}

\subsection{The limit of the boundary cost}
The limit of the specific boundary cost is the optimal stationary cost. For
jointly equivariant random measures and the unbalanced cost along integer side
lengths this is \citet[Theorem~2.2]{HW}; the lower bound is
\cref{cor:stationary-lower}, which follows their stationarization
\citep[Proposition~3.2]{HW}. For the upper bound we use the following exact
inequality, obtained by cutting the edges of a stationary coupling at the
boundary; it is a variant of \citet[Proposition~3.1 and Lemma~3.3]{HW} without
error term.

\begin{lemma}\label{lem:cutting}
Let $\q=\mathbf P(d\omega)q^\omega$ be an invariant coupling with $e(\q)<\infty$, and let
$Q\subset\R^d$ be a bounded open convex set. Then
\[
\E\,\Wb_Q\bigl(dx|_Q,\nu|_Q\bigr)\le e(\q)\,|Q|.
\]
\end{lemma}
\begin{proof}
Write $\rho_Q=\operatorname{dist}(\cdot,Q^c)$; the cost \eqref{eq:reservoir} on $Q$ is defined as
for $Q_L$. Fix $\omega$ such that $q^\omega$ couples $dx$ and $\omega$. For an edge $(x,y)$ let
$z_t=(1-t)x+ty$ and let $\ell(x,y)=|x-y|\int_0^1\mathbf1_Q(z_t)\,dt$ be the length of
$[x,y]\cap Q$, an interval since $Q$ is convex. Map $x$ to itself if $x\in Q$ and to
the point $\partial$ otherwise, and likewise $y$, and let $\gamma$ be the image of
$q^\omega$ restricted to $\{x\in Q\}\cup\{y\in Q\}$. On $Q$ the marginals of $\gamma$ are
$dx|_Q$ and $\nu|_Q$, and the two marginals of $\gamma$ have the same total mass, so $\gamma$ is
admissible in \eqref{eq:reservoir} (which allows different masses $s,t$ at $\partial$). An edge with both endpoints in $Q$ costs
at most $|x-y|^p=\ell^p$. If $x\in Q$ and $y\notin Q$, the segment leaves $Q$ after length
$\ell$, so the edge $(x,\partial)$ costs $\rho_Q(x)^p\le\ell^p$; the case $x\notin Q$, $y\in Q$ is
symmetric. Since $\ell\le|x-y|$ and $p\ge1$,
\[
\Wb_Q(dx|_Q,\nu|_Q)\le\int\ell(x,y)^p\,dq^\omega
\le\int_0^1\!\!\int|x-y|^p\mathbf1_Q(z_t)\,dq^\omega\,dt.
\]
For fixed $t$, the image of $\q$ under $(\omega,x,y)\mapsto(\omega,x,y,z_t)$ is invariant under
the diagonal maps of \cref{lem:MTP}, since $z_t$ commutes with translations, and
$|x-y|^p$ is invariant. By \cref{lem:MTP}, applied with the coordinates $z_t$
and $x$, $\E\int|x-y|^p\mathbf1_Q(z_t)\,dq^\omega=|Q|\,e(\q)$. Integrating in $t$ proves the
lemma.
\end{proof}

\begin{proposition}\label{prop:boundary-upper}
Along all real $L\to\infty$,
\begin{equation}\label{eq:boundary-stationary-energy}
\lim_{L\to\infty}L^{-d}\E B_L=e_\nu.
\end{equation}
\end{proposition}
\begin{proof}
The lower bound is \cref{cor:stationary-lower}. By \cref{lem:reservoir}(i)--(iii),
using the symmetry of $\Wb_{Q_L}$ and the intermediate measure $dx|_{Q_L}$,
\[
B_L\le(1+\varepsilon)^{p-1}\Wb_{Q_L}(dx|_{Q_L},\nu_L)+(1+\varepsilon^{-1})^{p-1}C_{d,p}L^{d+p}|a_L-1|^p
\]
for every $\varepsilon\in(0,1]$. By \cref{lem:cutting} with $\q=\q_\nu$ and $Q=Q_L$, the
expectation of the first term is at most $(1+\varepsilon)^{p-1}e_\nu L^d$, and
$\E|a_L-1|^p\le CL^{-p(d-\alpha)/2}$ by \eqref{eq:sigma-tails}. Hence
$\limsup_LL^{-d}\E B_L\le(1+\varepsilon)^{p-1}e_\nu+C_\varepsilon\limsup_LL^{p(2+\alpha-d)/2}$, and the
last term vanishes since $\alpha<d-2$. Let $\varepsilon\to0$.
\end{proof}

\begin{remark}
For the Poisson process, \eqref{eq:boundary-stationary-energy} along integers
follows from \citet[Theorem~1.2 and Proposition~4.1]{HW}, and the existence of
the limit along all real $L$ is \citet[Proposition~A.3]{CGPT}. One could also
deduce \eqref{eq:boundary-stationary-energy} from \citet[Theorem~2.2]{HW}, the
balancing estimate above, and monotonicity of the unbalanced cost under
restriction to a subcube for real $L$, after identifying the class of
equivariant couplings of \citet{HW} with that of \cref{def:invariant-couplings}.
\Cref{lem:cutting} avoids this identification and gives all real $L$
directly.
\end{remark}

\subsection{Strong screening}
\begin{theorem}\label{thm:finite-screen}
Along all real $L\to\infty$,
\begin{align}
L^{-d}\E K_L&\longrightarrow0,\label{eq:vanishing-shortcuts}\\
L^{-d}\E\int_{Q_L}|g_L-b_\nu|^pdx&\longrightarrow0,\label{eq:main-screen}
\end{align}
and the direct edges are uniformly integrable:
\begin{equation}\label{eq:direct-UI}
\lim_{M\to\infty}\limsup_{L\to\infty}L^{-d}\E
\int_{\mathsf D_L}|x-y|^p\mathbf1_{\{|x-y|>M\}}d\pi_L=0.
\end{equation}
\end{theorem}
\begin{proof}
By \eqref{eq:clipping-energy-identity}, \eqref{eq:deficit-decay} and
\eqref{eq:boundary-stationary-energy}, the invariant subcouplings $\q_L$ satisfy
the hypotheses of \cref{lem:stationary-graph}. Hence
\begin{equation}\label{eq:graph-fixed}
e(\q_L)\to e_\nu,\qquad
\gamma_L:=\int\mathbf1_{[0,1)^d}(x)|y-T_\nu(\omega,x)|^p\,d\q_L\to0.
\end{equation}
Subtracting $e(\q_L)$ from $L^{-d}\E B_L$ in \eqref{eq:clipping-energy-identity}
proves \eqref{eq:vanishing-shortcuts}. By \eqref{eq:shortcut-mass-bound}, letting
$L\to\infty$ at fixed $R$ and then $R\to\infty$,
\begin{equation}\label{eq:shortcutmass}
L^{-d}\E[\alpha_LM_L^b]\to0.
\end{equation}

Let $G_L=\{1/2\le a_L\le2\}$; on $G_L$, $a_L^{-1}\le2\alpha_L$ and $\alpha_L\ge1/2$.
Since $x-b_\nu(\omega,x)=T_\nu(\omega,x)$,
$g_L-b_\nu=\int_{\mathsf D_{L,x}}(T_\nu-y)\,\pi_{L,x}(dy)-(1-w_L)b_\nu$, and Jensen's inequality,
$0\le w_L\le1$ and $(1-w_L)^p\le1-w_L$ give
\begin{equation}\label{eq:common-screen-pointwise}
|g_L-b_\nu|^p\le2^{p-1}\Bigl[\int_{\mathsf D_{L,x}}|y-T_\nu(\omega,x)|^p\pi_{L,x}(dy)+(1-w_L)|b_\nu|^p\Bigr].
\end{equation}
The function $|y-T_\nu(\omega,x)|^p$ is invariant, since $T_\nu$ is exactly
equivariant, and it is evaluated in the global environment. By
\eqref{eq:unfolding},
\begin{equation}\label{eq:screen-direct-piece}
L^{-d}\E\Bigl[\mathbf1_{G_L}\int_{Q_L}\int_{\mathsf D_{L,x}}|y-T_\nu|^p\pi_{L,x}(dy)dx\Bigr]\le2\gamma_L\to0.
\end{equation}
Since $\int_{Q_L}(1-w_L)\,dx=a_L^{-1}M_L^b$,
\begin{equation}\label{eq:screen-missing-fraction}
L^{-d}\E\Bigl[\mathbf1_{G_L}\int_{Q_L}(1-w_L)\,dx\Bigr]\le2L^{-d}\E[\alpha_LM_L^b]\to0.
\end{equation}
For every $H>0$ and every random weight $0\le v(\omega,x)\le1$, stationarity gives
\begin{equation}\label{eq:correlated-truncation}
L^{-d}\E\int_{Q_L}v|b_\nu|^pdx\le HL^{-d}\E\int_{Q_L}v\,dx+\E\int_{[0,1)^d}|b_\nu|^p\mathbf1_{\{|b_\nu|^p>H\}}dx,
\end{equation}
without any independence between $v$ and $b_\nu$. We apply it with
$v=\mathbf1_{G_L}(1-w_L)$ and let $L\to\infty$, then $H\to\infty$. On $G_L^c$ we use
$|g_L|\le\sqrt dL$, $\mathbb P(G_L^c)\le C_kL^{-k}$ for every $k$ (\cref{lem:conc}) and
\eqref{eq:correlated-truncation} with $v=\mathbf1_{G_L^c}$. This proves
\eqref{eq:main-screen}.

For \eqref{eq:direct-UI}, write $z=x-y=b_\nu(\omega,x)+(T_\nu(\omega,x)-y)$ along a direct
edge. For $M>0$,
\begin{equation}\label{eq:tail-elementary}
|z|^p\mathbf1_{\{|z|>M\}}\le2^p\bigl[|b_\nu|^p\mathbf1_{\{|b_\nu|>M/2\}}+|y-T_\nu|^p\bigr].
\end{equation}
On $G_L$, integrating against $\mathbf1_{\mathsf D_L}\pi_L$ and normalizing by $L^d$, the
first term contributes at most
$2^{p+1}\E\int_{[0,1)^d}|b_\nu|^p\mathbf1_{\{|b_\nu|>M/2\}}dx$, by source domination and $a_L\le2$, and the second at most $2^{p+1}\gamma_L$, by
\eqref{eq:unfolding} and $\alpha_L\ge1/2$. On $G_L^c$,
$\int|x-y|^pd\pi_L\le d^{p/2}L^p\Sigma_L$ and
$L^{p-d}\E[\Sigma_L\mathbf1_{G_L^c}]\le L^{p-d}(\E\Sigma_L^2)^{1/2}\mathbb P(G_L^c)^{1/2}\le CL^p\mathbb P(G_L^c)^{1/2}\to0$
by \cref{lem:conc}. Let $L\to\infty$ and then $M\to\infty$.
\end{proof}

\begin{remark}\label{rem:GKT}
The uniform integrability \eqref{eq:direct-UI} of the direct-edge energies is
related to the higher integrability estimates for optimal displacements
obtained by \citet[Theorem~1.2]{GKT} for periodic bipartite matching with
$p\ge2$ and $d\ge3$: for every $q\ge1$, the $q$th moment of the displacement, per
unit volume, is bounded by $C(\log L)^{q(1+1/d)}$. An analogous estimate with
$q=2p$ for boundary-optimal plans, even with this logarithmic loss, would give
$L^{-d}\E J_L\lesssim L^{-p}(\log L)^{2p(1+1/d)}$ for the Taylor remainder $J_L$ of
\cref{lem:primal-Taylor}, but a logarithmically growing bound would not in
itself imply \eqref{eq:direct-UI}. Here uniform integrability follows instead
from the convergence of the specific energies and the uniqueness of the
stationary optimizer, for every $p\ge1$, without higher integrability or
large-scale regularity. It is qualitative and gives neither higher moments nor
rates.
\end{remark}

\section{A mesoscopic Poincar\'e inequality and flux cancellation}\label{sec:cutoff}
For $f\in L^p(Q_L)$ with zero mean set
\begin{equation}\label{eq:negative-norm-general}
\|f\|_{W^{-1,p}_\#(Q_L)}
=\sup\Bigl\{\Bigl|\int_{Q_L}f\varphi\,dx\Bigr|:\varphi\in W^{1,p'}(Q_L),\ \int_{Q_L}\varphi\,dx=0,\ \|\nabla\varphi\|_{L^{p'}(Q_L)}\le1\Bigr\}.
\end{equation}
For $p=1$ this is the dual Lipschitz seminorm on the convex cube. The supremum
may be restricted to a countable family (a dense subset of $W^{1,p'}$ if
$p'<\infty$, and, by the Arzel\`a--Ascoli theorem, of the $1$-Lipschitz functions
in $C(\overline Q_L)$ if $p'=\infty$), so the norms of random densities below are
measurable. For general $f\in L^p$ we apply the norm to $f-\fint_{Q_L}f$; since test functions have
zero mean, this does not change the pairing. The Poincar\'e inequality
$\|\varphi\|_{L^{p'}(Q_L)}\le C_{d,p}L\|\nabla\varphi\|_{L^{p'}(Q_L)}$ for mean-zero $\varphi$,
valid also for $p'=\infty$, gives
\begin{equation}\label{eq:primal-negP}
\Bigl\|f-\fint_{Q_L}f\Bigr\|_{W^{-1,p}_\#}\le C_{d,p}L\|f\|_{L^p(Q_L)}.
\end{equation}

\begin{lemma}\label{lem:two-scale}
Let $\eta\in C^2([0,1]^d)$ and $\eta_L(x)=\eta(x/L)$. Let $1\le h\le L$ with $L/h\in\mathbb N$,
tile $Q_L$ by the $(L/h)^d$ cubes $h(k+[0,1)^d)$, $k\in\{0,\dots,L/h-1\}^d$, and let
$P_hb$ be the function equal on each of these cubes to the average of $b$ over
it. For every $b\in L^p(Q_L;\R^d)$,
\begin{equation}\label{eq:two-scale-bound}
\Bigl\|b\cdot\nabla\eta_L-\fint_{Q_L}b\cdot\nabla\eta_L\Bigr\|_{W^{-1,p}_\#}
\le C_{d,p,\eta}\Bigl[\frac hL\|b\|_p+\|P_hb\|_p\Bigr].
\end{equation}
\end{lemma}
\begin{proof}
Let $\varphi$ have zero mean and $\|\nabla\varphi\|_{p'}\le1$, so $\|\varphi\|_{p'}\le CL$, and
put $\psi=\varphi\nabla\eta_L$, so that $|\nabla\psi|\le C(L^{-2}|\varphi|+L^{-1}|\nabla\varphi|)$ and
$\|\nabla\psi\|_{p'}\le C/L$. On each cube $Q'$ of the tiling,
$\int_{Q'}b\cdot\psi=\int_{Q'}(b-(b)_{Q'})\cdot(\psi-(\psi)_{Q'})+\int_{Q'}P_hb\cdot\psi$.
By H\"older's inequality and the Poincar\'e inequality on $Q'$, the first term
is at most $Ch\|b-(b)_{Q'}\|_{L^p(Q')}\|\nabla\psi\|_{L^{p'}(Q')}$ (for $p'=\infty$ this is
the oscillation bound for the Lipschitz function $\psi$). Summing over the
cubes and using $\|b-P_hb\|_p\le2\|b\|_p$, the first terms contribute at most
$C(h/L)\|b\|_p$. The second terms contribute at most
$\|P_hb\|_p\|\nabla\eta_L\|_\infty\|\varphi\|_{p'}\le C\|P_hb\|_p$. Since $\varphi$ has zero
mean, subtracting the mean of $b\cdot\nabla\eta_L$ does not change the pairing.
\end{proof}

\begin{proposition}\label{prop:full-cutoff}
Assume \eqref{eq:centering}. For every $\eta\in C^2([0,1]^d)$, with $\eta_L(x)=\eta(x/L)$, along all
real $L\to\infty$,
\begin{equation}\label{eq:main-flux-g}
L^{-d}\E\Bigl\|g_L\cdot\nabla\eta_L-\fint_{Q_L}g_L\cdot\nabla\eta_L\Bigr\|_{W^{-1,p}_\#}^p\longrightarrow0.
\end{equation}
Here $\nabla\eta_L(x)=L^{-1}(\nabla\eta)(x/L)$.
\end{proposition}
\begin{proof}
For $L\ge1$ let $N_L=\lfloor\sqrt L\rfloor$ and $h_L=L/N_L$, so that $L/h_L\in\mathbb N$,
$h_L\to\infty$ and $h_L/L\to0$. Since $P_{h_L}$ is a contraction in $L^p$, Minkowski's
inequality in $L^p(\Omega\times Q_L)$ gives
\[
L^{-d/p}\bigl(\E\|P_{h_L}g_L\|_p^p\bigr)^{1/p}\le L^{-d/p}\bigl(\E\|g_L-b_\nu\|_p^p\bigr)^{1/p}
+\mathcal A_p(h_L)^{1/p},
\]
where we used that, by stationarity of $b_\nu$, each of the $N_L^d$ cubes of the
tiling contributes $h_L^d\mathcal A_p(h_L)$ to $\E\|P_{h_L}b_\nu\|_p^p$. The first term tends to
zero by \eqref{eq:main-screen} and the second by
\eqref{eq:stationary-mean-zero}, since $h_L\to\infty$. Moreover
$\sup_{L\ge L_0}L^{-d}\E\|g_L\|_p^p<\infty$ for some $L_0$, by \eqref{eq:main-screen} and
$\E|\beta_\nu|^p=e_\nu$, so $(h_L/L)^pL^{-d}\E\|g_L\|_p^p\to0$. Raising
\eqref{eq:two-scale-bound} with $h=h_L$ to the power $p$ and taking expectations
proves \eqref{eq:main-flux-g}.
\end{proof}

\begin{remark}
For the layer cutoff $\eta=\eta_{\delta,L}$ and a constant vector $v$,
$v\cdot\nabla\eta$ has zero mean. If $v\ne0$, the affine test function
$L^{-d/p'}(v/|v|)\cdot(x-x_0)$, where $x_0$ is the centre of the cube,
has gradient norm one in \eqref{eq:negative-norm-general}. Since $\eta=1$
on $\partial Q_L$, integration by parts with $\eta-1$ gives
\[
L^{-d/p}\|v\cdot\nabla\eta\|_{W^{-1,p}_\#}
\ge |v|(1-L^{-d}V_\eta).
\]
Thus shrinking the layer does not make the contribution of a constant
displacement small in this norm.
\end{remark}

\section{The deterministic comparison}\label{sec:comparison}
In this section $L$ and the measures are fixed; nothing is random, and the
target is an arbitrary finite measure. The only external input is the
following transport inequality.

\begin{lemma}\label{lem:transport-negative}
Let $p\ge1$, $a\in[1/2,2]$, $\lambda=a\mathbf1_{Q_L}dx$, and let $\nu'=f\,dx$ be a measure
on $Q_L$ with bounded density and $\nu'(Q_L)=\lambda(Q_L)$. Then
\[
W_p^p(\nu',\lambda)\le C_{p,d}\|f-a\|_{W^{-1,p}_\#(Q_L)}^p,
\]
and one can take $C_{1,d}=1$.
\end{lemma}
\begin{proof}
For $p=1$ this is Kantorovich--Rubinstein duality: $W_1(\nu',\lambda)$ is the
supremum of $\int\varphi(f-a)\,dx$ over $1$-Lipschitz $\varphi$; one may subtract the
mean of $\varphi$, and on the convex cube the $1$-Lipschitz functions are those
with $\|\nabla\varphi\|_\infty\le1$. For $p>1$ this is \citet[Lemma~3.6]{HGT}, applied on
the Lipschitz domain $Q_1$ with weight identically one (for which the
weighted Poincar\'e inequality is the usual one) and lower bound $1/2$ on
the density of $\lambda$ (denoted $g_0$ there); the negative norm of \citet[(2.10)]{HGT} coincides with
\eqref{eq:negative-norm-general} for zero-mean densities. Under the dilation
$x=Ly$, both $W_p^p$ and $\|\cdot\|^p_{W^{-1,p}_\#}$ are multiplied by $L^{d+p}$, while
the densities are unchanged, so the constant does not depend on $L$.
\end{proof}

Fix $0<\delta\le1/16$ and $r=\delta L$. In this section $\eta$ denotes a cutoff on $Q_L$
(in the notation of \cref{sec:cutoff}, $\eta_{\delta,L}=(\eta_{\delta,1})_L$). We use the cutoff of
\citet[(4.3)--(4.4)]{HGT}: with $f_0(t)=10t^3-15t^4+6t^5$, let
$\xi_\delta:\R\to[0,1]$ be even, equal to $1$ on $[0,1/2-2\delta]$, to
$1-f_0((t-1/2+2\delta)/\delta)$ on $[1/2-2\delta,1/2-\delta]$, and to $0$ on
$[1/2-\delta,\infty)$, and let
\[
\eta_{\delta,L}(x)=1-\prod_{i=1}^d\xi_\delta(x_i/L-1/2)=\eta_{\delta,1}(x/L).
\]
Then $\eta=\eta_{\delta,L}$ satisfies
\begin{equation}\label{eq:cutoff-assumptions}
\begin{gathered}
0\le\eta\le1,\quad\eta=1\text{ on }\{\rho_L\le r\},\quad\eta=0\text{ on }\{\rho_L\ge2r\},\\
\|\nabla\eta\|_\infty\le C_d/r,\quad\|D^2\eta\|_\infty\le C_d/r^2,\quad
c_d\delta L^d\le V_\eta:=\int_{Q_L}\eta\,dx\le C_d\delta L^d.
\end{gathered}
\end{equation}
For a finite measure $\mu$ on $Q_L$ set
\begin{equation}\label{eq:primal-errors}
S_\eta=\int_{Q_L}\eta\,d\mu,\qquad
A_\eta=W_p^p\Bigl(\eta\mu,\frac{S_\eta}{V_\eta}\eta\,dx\Bigr).
\end{equation}

\begin{proposition}\label{prop:comparison}
Let $p\ge1$, $a\in[1/2,2]$, $\lambda=a\mathbf1_{Q_L}dx$, let $\mu$ be a finite measure
on $Q_L$ with $\mu(Q_L)=aL^d$, and let $\pi=a\,dx\,\pi_x$ be a $c_{b,p,L}$-optimal
coupling of $\lambda$ and $\mu$. Define $\mathsf D,\mathsf S,K,g$ from $\pi$ as in
\eqref{eq:branches}--\eqref{eq:barycentric-field}, let $\eta=\eta_{\delta,L}$, and
put
\[
\kappa=\frac{S_\eta}{aV_\eta},\qquad
J=\int_{\mathsf D}|x-y|^p\Bigl(\frac{|x-y|}L\Bigr)^pd\pi.
\]
Let $U=W_p^p(\lambda,\mu)$ and $B=\int c_{b,p,L}\,d\pi$. Then for every $\varepsilon\in(0,1]$,
\begin{equation}\label{eq:primal-comparison}
U-B\le C\varepsilon B+C\varepsilon^{1-p}\Bigl[A_\eta+L^p|\kappa-1|^p\int_{Q_L}\eta^p
+\Bigl\|g\cdot\nabla\eta-\fint_{Q_L}g\cdot\nabla\eta\Bigr\|_{W^{-1,p}_\#}^p+\delta^{-p}K+\delta^{-2p}J\Bigr],
\end{equation}
with $C=C(p,d)$. For $p=1$ the inequality holds without the term $C\varepsilon B$.
\end{proposition}
\begin{proof}
Write $\zeta=1-\eta$ and $\pi_x(\zeta)=\int\zeta\,d\pi_x$, and let
\begin{equation}\label{eq:common-interpolation}
\mu_1=\eta\mu+a\pi_x(\zeta)\,dx,\qquad
\mu_2=\frac{S_\eta}{V_\eta}\eta\,dx+a\pi_x(\zeta)\,dx.
\end{equation}
Since $a\int\pi_x(\zeta)\,dx=\int\zeta\,d\mu=aL^d-S_\eta$, both have mass $aL^d$. By the
triangle inequality for $W_p$ and
$(s+t)^p\le(1+\varepsilon)^{p-1}s^p+(1+\varepsilon^{-1})^{p-1}t^p$,
\begin{equation}\label{eq:primal-triangle}
U\le(1+C_p\varepsilon)W_p^p(\mu,\mu_1)+C_p\varepsilon^{1-p}\{W_p^p(\mu_1,\mu_2)+W_p^p(\mu_2,\lambda)\},
\end{equation}
and for $p=1$ the first coefficient is one.

\emph{First leg.} The plan $\zeta(y)\pi(dx,dy)$ couples $a\pi_x(\zeta)dx$ with $\zeta\mu$;
with the diagonal coupling of $\eta\mu$ it transports $\mu_1$ to $\mu$. On $\mathsf D$
its cost is at most the boundary cost. If $\zeta(y)>0$ on a strict shortcut, then
$\rho_L(y)>r$, and since $|x-y|\le\sqrt dL$ the edge costs at most
$d^{p/2}\delta^{-p}(\rho_L(x)^p+\rho_L(y)^p)$. Hence
\begin{equation}\label{eq:primal-first}
W_p^p(\mu,\mu_1)\le B+d^{p/2}\delta^{-p}K.
\end{equation}

\emph{Second leg.} The measures $\mu_1,\mu_2$ share $a\pi_x(\zeta)dx$, so
\begin{equation}\label{eq:primal-second}
W_p^p(\mu_1,\mu_2)\le A_\eta.
\end{equation}

\emph{Third leg.} Since $\pi_x$ is a probability measure,
\begin{equation}\label{eq:primal-decomp}
\begin{split}
a^{-1}\frac{d(\mu_2-\lambda)}{dx}=\kappa\eta-\pi_x(\eta)={}&(\kappa-1)\eta+g\cdot\nabla\eta+R_{\rm dir}+R_{\rm short},\\
R_{\rm dir}(x)={}&\int_{\mathsf D_x}[\eta(x)-\eta(y)-(x-y)\cdot\nabla\eta(x)]\,\pi_x(dy),\\
R_{\rm short}(x)={}&\int_{\mathsf S_x}[\eta(x)-\eta(y)]\,\pi_x(dy).
\end{split}
\end{equation}
By \cref{lem:transport-negative}, which applies since $\mu_2$ has the bounded density
$a[\kappa\eta+\pi_x(\zeta)]\le a(\kappa+1)$ and the same mass as $\lambda$,
$W_p^p(\mu_2,\lambda)\le C\|\cdot\|^p_{W^{-1,p}_\#}$ of the
right side of \eqref{eq:primal-decomp}, since $a\le2$. We subtract the spatial mean
from each term; their sum has zero mean. By \eqref{eq:primal-negP}, the term
$(\kappa-1)\eta$ contributes $CL^p|\kappa-1|^p\int\eta^p$, and the flux is kept. If
$\eta(x)\ne\eta(y)$ then $\max(\rho_L(x),\rho_L(y))>r$, so on $\mathsf S$ this forces
$c_{b,p,L}(x,y)>r^p$; as $|R_{\rm short}|\le1$,
$\int|R_{\rm short}|^p\le a^{-1}\pi\{\mathsf S\cap[\eta(x)\ne\eta(y)]\}\le K/(ar^p)$.
Taylor's formula on the convex cube and Jensen's inequality give
$\int|R_{\rm dir}|^p\le Ca^{-1}r^{-2p}\int_{\mathsf D}|x-y|^{2p}d\pi$. After
multiplication by $L^p$ (from \eqref{eq:primal-negP}) these become $C\delta^{-p}K$ and
$C\delta^{-2p}J$. Inserting \eqref{eq:primal-first}, \eqref{eq:primal-second} and
this bound into \eqref{eq:primal-triangle}, and using $1+C_p\varepsilon\le C\varepsilon^{1-p}$
in front of the shortcut term, proves \eqref{eq:primal-comparison}.
\end{proof}

\begin{lemma}\label{lem:primal-Taylor}
Along all real $L\to\infty$,
\begin{equation}\label{eq:primal-Taylor-vanishes}
L^{-d}\E\int_{\mathsf D_L}|x-y|^p\Bigl(\frac{|x-y|}L\Bigr)^pd\pi_L\longrightarrow0.
\end{equation}
\end{lemma}
\begin{proof}
For $M>0$, split according to $|x-y|\le M$ or $|x-y|>M$. The first part is at
most $(M/L)^pB_L$, since $|x-y|^p\le c_{b,p,L}$ on $\mathsf D_L$; the second at
most $d^{p/2}\int_{\mathsf D_L}|x-y|^p\mathbf1_{\{|x-y|>M\}}d\pi_L$. Use
\eqref{eq:boundary-stationary-energy} and \eqref{eq:direct-UI}, letting first
$L\to\infty$ and then $M\to\infty$. No moment of order $2p$ is needed.
\end{proof}

\section{The boundary layer and the proof of the main theorem}\label{sec:conclusion}
It remains to estimate the transport cost $A_\eta$ inside the boundary layer
and to collect the error terms of \cref{prop:comparison}.

\begin{lemma}\label{lem:endpoint-shell}
Let $\delta=2^{-k}$ with $k\ge4$ an integer, let $\eta=\eta_{\delta,L}$, and let
$S_\eta=\int_{Q_L}\eta\,d\nu_L$. There is a function $\omega_p$ on dyadic numbers,
depending only on $p$, $d$ and the constants in \ref{A2}, with $\omega_p(\delta)\to0$ as $\delta\to0$,
such that
\begin{equation}\label{eq:endpoint-shell}
\limsup_{L\to\infty}L^{-d}\E W_p^p\Bigl(\eta\nu_L,\frac{S_\eta}{V_\eta}\eta\,dx\Bigr)\le\omega_p(\delta).
\end{equation}
\end{lemma}
\begin{proof}
Suppose first that $p>1$. We use the dyadic construction of
\citet[Lemma~4.5]{HGT}, treating all scales above $r=\delta L$ in a single
comparison. Write $m=\eta\,dx$, and let $\mathcal Q_j$ be the dyadic
partition of $Q_L$ at side length $\ell_j=L2^{-j}$. For a cell $Q$ with
$m(Q)>0$ put $\kappa_Q=m(Q)^{-1}\int_Q\eta\,d\nu_L$, and define
$\lambda^{(j)}=\sum_{Q\in\mathcal Q_j}\kappa_Q m|_Q$, with zero contribution
from cells with $m(Q)=0$. Stationarity and intensity one imply that the
deterministic subdivision boundaries and the sets with $m(Q)=0$ carry
no $\eta\nu_L$ mass almost surely. All $\lambda^{(j)}$ have mass $S_\eta$,
and $\lambda^{(0)}=(S_\eta/V_\eta)m$.

We use two properties of the weight. For $j\ge k$ and $Q\in\mathcal Q_j$
with $m(Q)>0$, one has $m(Q)\ge c_d |Q|\sup_Q\eta$ and, for $s=p'$,
\[
\inf_{t\in\R}\|\varphi-t\|_{L^s(m|_Q)}
\le C_{d,s}\ell_j\|\nabla\varphi\|_{L^s(m|_Q)}
\qquad(\varphi\in C^1(\overline Q)).
\]
The same Poincar\'e inequality holds on $Q_L$ with right side
$C_{d,s,\delta}L\|\nabla\varphi\|_{L^s(m)}$. To see this, $\eta$ is comparable,
within factors depending only on $d$, to the sum of its $2d$ face weights.
A face weight at distance $t$ from that face is $1$ for $0\le t\le r$,
is $f_0((2r-t)/r)$ for $r\le t\le2r$, and vanishes beyond $2r$.
In particular it is monotone in the normal coordinate and is comparable
on its support to $\min\{1,((2r-t)/r)^3\}$.
Each such weight on a rectangle satisfies a Poincar\'e inequality with
constant bounded by a multiple of the largest side. In the normal direction,
for a nondecreasing weight $w$ on $(a,b)$ use
$|\varphi(x)-\varphi(b)|^s\le (b-a)^{s-1}\int_x^b|\varphi'|^s$ and
$\int_a^z w\le(b-a)w(z)$. Subtracting the weighted mean costs at most a
factor two. Averaging in the remaining coordinates and applying the
ordinary Poincar\'e inequality on their rectangle gives the product estimate.

At scales $\ell_j\le r$ the planes $t=r,2r$ lie on the grid. Every active
face weight is bounded below by a fixed fraction of its supremum on the
half of $Q$ nearer its face. There are no opposite active faces in one
cell, so these halves have a common subrectangle of volume at least
$2^{-d}|Q|$. This gives the stated bound on $m(Q)$. It also allows us to
replace each face mean by the unweighted average on that subrectangle:
by Jensen's inequality the $L^s$ error of this replacement for each
face weight is bounded by its Poincar\'e error times a uniform constant.
On $Q_L$, the strips of width $r$ along any two nonopposite faces overlap
in a rectangle on which both weights are one. The graph connecting such
faces is connected for $d\ge2$. Jensen's inequality on the overlaps
bounds differences of the face means by the sum of their Poincar\'e errors
divided by the $s$th root of the overlap volume. Using one face mean as
the common constant yields the claimed inequality on $Q_L$, with a
constant depending on $\delta$.

Consider a parent $Q$ and a partition of it into cells $Q'$ at the
next scale, or take $Q=Q_L$ and the partition $\mathcal Q_k$. Let
$F=\sum_{Q'}\kappa_{Q'}\mathbf1_{Q'}$. On $\{\kappa_Q\ge1/2\}$ the weighted
transport estimate of \citet[Lemma~3.6]{HGT} and the preceding Poincar\'e
inequality imply
\[
W_p^p(Fm|_Q,\kappa_Q m|_Q)
\le C\,\operatorname{diam}(Q)^p \int_Q|F-\kappa_Q|^p\,dm,
\]
where $C$ may depend on $\delta$ for $Q=Q_L$. To apply the estimate
with the possibly vanishing weight $\eta$, add $\epsilon\kappa_Q\,dx|_Q$
to both measures and use the positive weight $\eta+\epsilon$. The
difference pairs with a test function as $\int_Q(F-\kappa_Q)\varphi\,dm$
and annihilates constants. The weighted Poincar\'e inequality on $m|_Q$
bounds this pairing by the displayed right side to the power $1/p$
times the gradient norm in the larger weight. The constant in the
negative-norm bound of HGT is independent of the weight, as seen from
its proof by dynamical interpolation. Letting $\epsilon\downarrow0$
and taking a weak limit of optimal plans on $\overline Q^2$ gives the
estimate. On $\{\kappa_Q<1/2\}$, use the diameter bound
$W_p^p\le\operatorname{diam}(Q)^p m(Q)\kappa_Q$ and
$\mathbb P(\kappa_Q<1/2)\le 2^p\E|\kappa_Q-1|^p$.

For cells at scales $\ell_j\ge1$ with $j\ge k$, \ref{A2} and
$m(Q)\ge c_d|Q|\sup_Q\eta$ give
$\|\kappa_Q-1\|_{L^p(\mathbb P)}\le C\ell_j^{-(d-\alpha)/2}$.
For $Q=Q_L$ the bound is $C_\delta L^{-(d-\alpha)/2}$ by
\eqref{eq:cutoff-assumptions}. The same bound with $C_\delta$ holds on
$\mathcal Q_k$ since $\ell_k=\delta L$. Put $\gamma=(d-\alpha)/2-1>0$.
Taking expectations in the parent estimates and adding disjoint cells yields
\[
\begin{split}
\E W_p^p(\lambda^{(0)},\lambda^{(k)})
&\le C_\delta V_\eta L^{-p\gamma},\\
\E W_p^p(\lambda^{(j)},\lambda^{(j+1)})
&\le C V_\eta \ell_j^{-p\gamma}\qquad(j\ge k,\ \ell_{j+1}\ge1).
\end{split}
\]
Here the integral of $|F-\kappa_Q|^p$ is estimated using the moment bounds
for the parent and its children, and $\sum_{Q\in\mathcal Q_j}m(Q)=V_\eta$.
For fixed $\delta$ and sufficiently large $L$, choose $J\ge k$ with
$1\le\ell_J<2$. The diameter bound in the finest cells gives
$\E W_p^p(\lambda^{(J)},\eta\nu_L)\le C V_\eta$.
The triangle inequality for $W_p$, followed by Minkowski in probability,
allows us to sum the $p$th roots of these bounds.
Since $\sum_{j=k}^{J-1}\ell_j^{-\gamma}\le\sum_{i\ge1}2^{-i\gamma}$, we obtain
\[
(\E A_\eta)^{1/p}\le V_\eta^{1/p}(C+C_\delta L^{-\gamma}).
\]
Thus \eqref{eq:endpoint-shell} holds with $\omega_p(\delta)=C\delta$.

For $p=1$ we reduce to $p=2$. The two measures in \eqref{eq:endpoint-shell} have
the common mass $S_\eta$, and for measures of equal mass $m$ the unnormalized
costs satisfy $W_1\le m^{1/2}(W_2^2)^{1/2}$, by Jensen's inequality applied to an
optimal plan for $W_2^2$. Hence, by the Cauchy--Schwarz inequality and
$\E S_\eta=V_\eta\le C\delta L^d$,
\[
L^{-d}\E W_1\Bigl(\eta\nu_L,\frac{S_\eta}{V_\eta}\eta\,dx\Bigr)
\le\bigl(L^{-d}V_\eta\bigr)^{1/2}\Bigl(L^{-d}\E W_2^2\Bigl(\eta\nu_L,\frac{S_\eta}{V_\eta}\eta\,dx\Bigr)\Bigr)^{1/2},
\]
and the case $p=2$ gives \eqref{eq:endpoint-shell} with
$\omega_1(\delta)=(C\delta\,\omega_2(\delta))^{1/2}$.
\end{proof}

\begin{proposition}\label{prop:pgt1-gap}
Under the assumptions of \cref{thm:general}, including \eqref{eq:centering}, $L^{-d}\E[U_L-B_L]\to0$ along all real $L\to\infty$.
\end{proposition}
\begin{proof}
Let $G_L=\{1/2\le a_L\le2\}$, fix $\varepsilon\in(0,1]$ and a dyadic $\delta\le1/16$, and
apply \cref{prop:comparison} on $G_L$ with $\mu=\nu_L$, $\pi=\pi_L$ and
$\eta=\eta_{\delta,L}$. We bound the normalized expectation of each term in
\eqref{eq:primal-comparison}.

The layer term has $\limsup_LL^{-d}\E A_{\eta_{\delta,L}}\le\omega_p(\delta)$ by
\cref{lem:endpoint-shell}. For the mass correction, on $G_L$,
$|\kappa-1|\le2V_\eta^{-1}(|S_\eta-V_\eta|+|a_L-1|V_\eta)$. By \cref{lem:conc},
$\E|S_\eta-V_\eta|^p\le CL^{p(d+\alpha)/2}$ and $\E|a_L-1|^p\le CL^{-p(d-\alpha)/2}$. Since $\int\eta^p\le V_\eta$
and $V_\eta\ge c\delta L^d$,
\[
L^{-d}\E\Bigl[\mathbf1_{G_L}L^p|\kappa-1|^p\int\eta^p\Bigr]\le C(\delta)L^{p(2+\alpha-d)/2}\to0.
\]
The flux term vanishes by \cref{prop:full-cutoff}, applied to the fixed profile
$\eta_{\delta,1}\in C^2([0,1]^d)$; the shortcut term vanishes by
\eqref{eq:vanishing-shortcuts}; the Taylor term vanishes by
\cref{lem:primal-Taylor}. On $G_L^c$ we use $0\le U_L-B_L\le d^{p/2}L^p\Sigma_L$ and
$L^{p-d}\E[\Sigma_L\mathbf1_{G_L^c}]\le CL^p\mathbb P(G_L^c)^{1/2}\to0$ by \cref{lem:conc}. Using also
\eqref{eq:boundary-stationary-energy},
\[
0\le\limsup_{L\to\infty}L^{-d}\E(U_L-B_L)\le C\{\varepsilon e_\nu+\varepsilon^{1-p}\omega_p(\delta)\},
\]
where for $p=1$ the term $\varepsilon e_\nu$ is absent. Let $\delta\downarrow0$ along dyadic values, and then
$\varepsilon\downarrow0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:general}]
By \cref{cor:stationary-lower} and \cref{prop:stationary}, $e_\nu<\infty$, the
optimal stationary coupling exists, is unique and is induced by the
equivariant map $T_\nu$, and $e_\nu>0$ unless $\nu=dx$ almost surely. Under
\eqref{eq:centering}, \cref{prop:pgt1-gap} gives \eqref{eq:main}. By
\eqref{eq:finite-sandwich}, $0\le L^{-d}\E[U_L-T_L]\le L^{-d}\E[U_L-B_L]\to0$,
and similarly for $T_L-B_L$. By \eqref{eq:boundary-stationary-energy} all three
specific costs converge to $e_\nu$.
\end{proof}

\begin{proposition}\label{prop:centering-necessary}
Let $d\ge3$, $1\le p<\infty$, and let $\nu$ satisfy \ref{A1}--\ref{A2}, almost surely purely
atomic if $p=1$; the centering condition \eqref{eq:centering} is \emph{not} assumed. Then
$L^{-d}\E B_L\to e_\nu$ along all real $L\to\infty$, and
\[
\liminf_{L\to\infty}L^{-d}\E U_L=e_\nu\quad\Longrightarrow\quad\text{\eqref{eq:centering} holds.}
\]
Consequently \eqref{eq:centering}, $\lim_LL^{-d}\E U_L=e_\nu$ and \eqref{eq:main} are equivalent.
\end{proposition}
\begin{proof}
By \cref{cor:stationary-lower}, \cref{prop:boundary-upper} and $B_L\le U_L$,
$e_\nu\le\lim_LL^{-d}\E B_L\le\liminf_LL^{-d}\E U_L$, where the first limit exists and equals
$e_\nu$; none of this uses \eqref{eq:centering}. Let $L_n\to\infty$ with $L_n^{-d}\E U_{L_n}\to e_\nu$.

\emph{Stationarization of ordinary optimizers.} Choose measurably a $|x-y|^p$-optimal plan
$\pi^U_L$ of $\lambda_L$ and $\nu_L$. The proof of \cref{lem:clipped-stationary}, with $\mathsf D_L$
replaced by $Q_L^2$ (so that $M^b_L=0$), gives invariant subcouplings $\q_L$ satisfying
\eqref{eq:unfolding} with $\pi_L$ replaced by $\pi^U_L$, with $e(\q_L)\le L^{-d}\E U_L$ and,
by \eqref{eq:deficit-bound} and \eqref{eq:one-cell-deficits}, $\theta(\q_L)\le L^{-d}\E|\Sigma_L-L^d|\to0$.
By \cref{lem:stationary-graph},
$\int\mathbf1_{[0,1)^d}(x)|y-T_\nu|^p\,d\q_{L_n}\to0$.

\emph{Mean displacement of ordinary plans.} Since $\int_{Q_L}(x-x_0)\,dx=0$ for the centre $x_0$
of $Q_L$ and $\lambda_L,\nu_L$ have the same mass, every coupling $\pi$ of $\lambda_L,\nu_L$ satisfies
$\int(x-y)\,d\pi=-\int_{Q_L}(y-x_0)\,(d\nu-dy)$. Applying \eqref{eq:A2} to each coordinate of
$y-x_0$, shifted by $\sqrt dL/2$ to be nonnegative and bounded by $\sqrt dL$ (the shift costs a term $L\,|\Sigma_L-L^d|$, of the same order),
\[
L^{-d}\,\E\Bigl|\int(x-y)\,d\pi^U_L\Bigr|\le CL^{-d}\,L\,L^{(d+\alpha)/2}=CL^{(2+\alpha-d)/2}\to0,
\]
because $\alpha<d-2$.

\emph{Conclusion.} Let $A\in\mathcal I$ and $i\le d$. The functions $F^\pm=\mathbf1_A(\omega)(x-y)_i^\pm$ are
invariant, and integrable against $\mathbf1_{[0,1)^d}(x)\q_L$ since $p\ge1$ and $e(\q_L)<\infty$. By
\eqref{eq:unfolding}, with $0\le\alpha_L\le1$,
\[
\Bigl|\int\mathbf1_{[0,1)^d}(x)\mathbf1_A(x-y)_i\,d\q_{L}\Bigr|\le L^{-d}\,\E\Bigl|\int(x-y)\,d\pi^U_L\Bigr|\to0 .
\]
Since $\q_{L_n}$ converges to the graph of $T_\nu$ in the sense above, and its source marginal on
$\Omega\times[0,1)^d$ has a density $\varrho_n\le1$ with respect to $m_\Lambda=\mathbf P\otimes\mathbf1_\Lambda dx$,
$\Lambda=[0,1)^d$, and $\int\varrho_n\,dm_\Lambda=1-\theta(\q_{L_n})\to1$, we get
$\varrho_n\to1$ in $L^1(m_\Lambda)$, and
\[
\begin{split}
\int\mathbf1_\Lambda(x)\mathbf1_A(x-y)_i\,d\q_{L_n}
&=\int\mathbf1_A b_{\nu,i}\varrho_n\,dm_\Lambda
  +O\Bigl(\int\mathbf1_\Lambda(x)|y-T_\nu|\,d\q_{L_n}\Bigr)\\
&\longrightarrow\E[\mathbf1_A\beta_{\nu,i}].
\end{split}
\]
Indeed the error term tends to $0$ by Jensen (the measures have mass at most one), and
$\int\mathbf1_Ab_{\nu,i}\varrho_n\,dm_\Lambda\to\int\mathbf1_Ab_{\nu,i}\,dm_\Lambda$ because
$|b_\nu|\in L^1(m_\Lambda)$ and $0\le1-\varrho_n\le1$ with $1-\varrho_n\to0$ in measure; finally
$\int\mathbf1_Ab_{\nu,i}\,dm_\Lambda=\E[\mathbf1_A\beta_{\nu,i}]$ by stationarity and $A\in\mathcal I$.
Hence $\E[\mathbf1_A\beta_\nu]=0$ for every $A\in\mathcal I$, which is \eqref{eq:centering}. The last assertion
follows from \cref{prop:pgt1-gap}, $\lim L^{-d}\E B_L=e_\nu$ and \eqref{eq:finite-sandwich}.
\end{proof}

\begin{remark}\label{rem:noncentered}
For $p=3/2$, there is a stationary measure satisfying \ref{A1}--\ref{A2} with
$\alpha=0$ for which $L^{-d}\E U_L$ has strictly larger lower limit than
$e_\nu$. To construct it, fix a smooth function $\psi$ supported in $B_1$
such that $\int|\nabla\psi|\nabla\psi\,dx\ne0$. Indeed, take
$f(x_1)g(x'/R)$ with $g\ge0$ smooth, compactly supported and nonzero, and
$f'$ the difference of two disjoint smooth nonnegative bumps of equal
integral and different squared integrals. After division by $R^{d-1}$,
the first component of the displacement integral converges as $R\to\infty$
to $\int |f'|f'\int g^2\ne0$. A spatial dilation puts the support in $B_1$.

Let $\mathcal Z$ consist of points of a unit Poisson process with no other
point within distance $4$. For a sufficiently small constant $a>0$, set
\[
u(x)=a\sum_{z\in\mathcal Z}\psi(x-z),\qquad
T(x)=x-|\nabla u(x)|\nabla u(x),\qquad \nu=T_\#dx .
\]
The supports are disjoint, so we may choose $a$ such that
$\operatorname{osc}u<2/3$, $\|D^2u\|_\infty<1/2$, and $|T(x)-x|<1$.
The map and its graph are equivariant on the Poisson space. The bounded
displacement ensures local finiteness, and mass transport gives intensity
one. The restriction of $\nu$ to any unit cube is determined by the Poisson
process within distance $6$ of that cube. Its mass is bounded by the volume
of the $1$-neighbourhood of the cube. Partition the unit cubes of the
integer grid into finitely many classes, with disjoint $6$-neighbourhoods
within each class. For a test function in \eqref{eq:A2}, the centred
integrals on the grid cubes of each class are independent and bounded in
absolute value by $C_d\|f\|_\infty$. A sum of $N$ such variables has
$L^q$ norm at most $C_{d,q}\sqrt N\|f\|_\infty$, by expanding an even moment
of order at least $q$ and using centering. There are
$O_d(\operatorname{diam}(Q)^d)$ cubes to consider, proving \ref{A2}.

For $h(z)=\frac23|z|^{3/2}$ put $v(y)=\inf_x(h(x-y)-u(x))$. All minimizers
lie in $B_1(y)$ by comparison with $x=y$. On that ball $h(\cdot-y)$ is
$1/2$-strongly convex, and hence $h(\cdot-y)-u$ is strictly convex there.
For $y=T(x)$, the point $x$ is in the ball and solves its first-order
condition. Therefore $u(x)+v(y)\le h(x-y)$, with equality on the graph.
The potentials are bounded and equivariant on the Poisson space. Their
expected integrals per unit volume depend only on the marginals, using
\cref{lem:MTP} to place the indicator on the target for $v$. Any stationary
competitor on the space of $\nu$ can be lifted by evaluating its kernel at
the $\nu$ constructed on the Poisson space. This proves optimality of
the projected graph coupling, and \cref{prop:stationary} identifies it with
$\q_\nu$. By stationarity, $\mathcal Z$ has some positive intensity
$\lambda_{\mathcal Z}$ (positivity follows by requiring one point in a
small ball and none in its $4$-neighbourhood outside that ball). Thus
\[
\E\beta_\nu=\E\int_{[0,1)^d}(x-T(x))\,dx
=\lambda_{\mathcal Z}a^2\int|\nabla\psi|\nabla\psi\,dx\ne0 .
\]
The strict gap follows from \cref{prop:centering-necessary}.
\end{remark}

\begin{remark}\label{rem:A2-needed}
For the randomly shifted lattice
$\nu=\sum_{k\in\mathbb Z^d}\delta_{k+U}$, with $U$ uniform on $(0,1)^d$,
the costs can differ even for $p=2$ (see \citep[Remark~1.4]{HW}).
The lattice satisfies \ref{A1}, but \ref{A2} fails: for integer $L$ the
test $f(x)=\mathbf1_{\{\{x_1\}<1/2\}}$ on $Q_L$, with $\{x_1\}$ the
fractional part, gives an absolute discrepancy $L^d/2$.
The nearest-point allocation is stationary, is optimal by pointwise
minimization, and has specific quadratic cost $d/12$. Its displacement
is centered by \cref{prop:centering}(a). On integer cubes
$a_L=1$, so \cref{lem:cutting,lem:reservoir} give
$L^{-d}\E B_L\le d/12$. For the ordinary cost the optimal plan is the product
of the one-dimensional monotone transports, each of which sends
$[k,k+1)$ to $k+U_i$. Indeed, quadratic cost is additive in the coordinates
and the coordinate projections of any coupling are admissible in the
one-dimensional problems after normalizing the mass. It follows that
\[
L^{-d}U_L=\sum_{i=1}^d \bigl(\tfrac1{12}+(U_i-\tfrac12)^2\bigr),
\qquad L^{-d}\E(U_L-B_L)\ge \tfrac d{12}.
\]
\end{remark}

\begin{proof}[Proof of \cref{thm:main}]
By \cref{lem:marks}, $\nu^W$ satisfies \ref{A1}--\ref{A2} with $\alpha=0<d-2$, it is
purely atomic, and its law is ergodic and invariant under $x\mapsto-x$. By
\cref{prop:centering}(b) the centering condition holds, and
\cref{thm:general} applies. Finally $\nu^W$ is not Lebesgue measure, so
$e_W>0$.
\end{proof}

\begin{remark}\label{rem:order}
The parameters are removed in the order $L\to\infty$ (with the mesoscopic block
size $h_L$ of \cref{prop:full-cutoff} tied to $L$), then $\delta\downarrow0$ along dyadic
values, then $\varepsilon\downarrow0$; no rate is claimed. The condition $\alpha<d-2$ enters
through the decay $L^{p(2+\alpha-d)/2}\to0$ of the mass corrections, the
boundary-layer estimate and the ordinary cost bound.
The centering condition \eqref{eq:centering} is used only in
\cref{prop:full-cutoff}, and atomicity of $\nu$ only for the uniqueness of the
stationary optimizer when $p=1$.
\end{remark}

\section{Applications to matching}\label{sec:applications}
\subsection{Unit marks: semi-discrete matching}\label{sec:conj}
For $W\equiv1$, $\nu$ is the Poisson process, $e_1(p,d)=e_*(p,d)$ is the cost of the
optimal stationary allocation of \citet{HS}, and \cref{thm:main} states that
the periodic, ordinary and boundary semi-discrete Poisson costs per unit volume
converge to $e_*(p,d)$ for every $p\ge1$, $d\ge3$. Let $Q=(0,1)^d$, let
$X_1,\ldots,X_n$ be independent uniform points in $Q$ and $\mu_n=\sum_{i=1}^n\delta_{X_i}$.
\citetn{CGPT} consider
\[
\bar c_{p,d}=\limsup_{n\to\infty}n^{p/d-1}\E W_p^p(\mu_n,n\mathbf1_Q),\qquad
\underline c_{p,d}=\liminf_{n\to\infty}n^{p/d-1}\E W^{b,p}_Q(\mu_n,n\mathbf1_Q),
\]
and conjecture that $\underline c_{p,d}=\bar c_{p,d}$ for every $p$ and $d$
\citep[Remark~1.3]{CGPT}. For measures of equal mass, $W^{b,p}_Q$ is the
transport cost for $c_{b,p,1}$ (\cref{lem:reservoir,rem:reservoir-equivalence}).

\begin{corollary}\label{cor:fixed-n}
For every $d\ge3$ and $p\ge1$, with $c_{\rm per}=d_1^{\rm per}(x,y)^p$,
\begin{align*}
\lim_{n\to\infty}n^{p/d-1}\E W_p^p(\mu_n,n\mathbf1_Q)
&=\lim_{n\to\infty}n^{p/d-1}\E\operatorname{OT}_{c_{\rm per}}(\mu_n,n\mathbf1_Q)\\
&=\lim_{n\to\infty}n^{p/d-1}\E W^{b,p}_Q(\mu_n,n\mathbf1_Q)=e_*(p,d).
\end{align*}
In particular $\underline c_{p,d}=\bar c_{p,d}=e_*(p,d)$.
\end{corollary}
\begin{proof}
Let $f(m)=\E W_p^p(\mu_m,m\mathbf1_Q)$, $f^{\rm per}(m)$ and $f^b(m)$ the analogous
expectations, let $N_n$ be Poisson with mean $n$, independent of the points,
and put $L=n^{1/d}$. After the rescaling $x\mapsto x/L$, the pair $(\lambda_L,\nu_L)$
for unit marks has the law of $(N_n\mathbf1_Q,\mu_{N_n})$, and the three costs are
multiplied by $L^{-p}$. Since $n^{p/d-1}=L^{p-d}$, \cref{thm:main} gives
$n^{p/d-1}\E f(N_n)=L^{-d}\E U_L^1\to e_*$ and likewise for $f^b$. By the
de-Poissonization of \citet[Proposition~A.1]{CGPT}, which applies to the
ordinary and the boundary costs,
$\limsup_nn^{p/d-1}f(n)\le e_*$ and $\liminf_nn^{p/d-1}f^b(n)\ge e_*$. Since
$f^b\le f^{\rm per}\le f$ by \eqref{eq:cost-sandwich}, all three sequences
converge to $e_*$.
\end{proof}

The equality of the constants also gives the limit for samples of a general
law. \citetn[Theorem~1.1]{HGT} collect, from \citet{dereich2013constructive},
\citet{barthe2013combinatorial} and \citet{GoldmanTrevisan2023}, asymptotic upper and
lower bounds in which the constants are the limits of
$L^{-d}\E U_L^1$ and $L^{-d}\E B_L^1$; they note that the existence of the limit
would follow from the equality of these constants
\citep[Section~1.1]{HGT}.

\begin{corollary}\label{cor:nonuniform}
Let $d\ge3$, $p\ge1$, and let $\lambda$ be a probability measure on $\R^d$ with
absolutely continuous part $\lambda_a\,dx$. Assume that either
\begin{enumerate}[(i)]
\item $p<d/2$ and $\int|x|^q\,d\lambda<\infty$ for some $q>dp/(d-p)$; or
\item $\lambda$ is supported on the closure of a bounded connected open set
$D$ which is $C^2$ or convex, and $\lambda=\lambda_a\mathbf1_D dx$ with
$\lambda_a$ H\"older continuous and bounded above and below by positive
constants on $D$.
\end{enumerate}
In case (i) use $D=\R^d$ if (ii) is not assumed.
If $X_1,X_2,\ldots$ are independent with law $\lambda$, then
\[
\lim_{n\to\infty}n^{p/d}\,\E W_p^p\Bigl(\frac1n\sum_{i=1}^n\delta_{X_i},\lambda\Bigr)
=e_*(p,d)\int_D\lambda_a^{1-p/d}\,dx.
\]
\end{corollary}
\begin{proof}
In case (i), \citetn[Theorem~1.1]{HGT} bound the lower and upper limits by
the respective limits of $L^{-d}\E B_L^1$ and $L^{-d}\E U_L^1$ multiplied
by $\int_{\R^d}\lambda_a^{1-p/d}\,dx$. These constants agree by
\cref{thm:main}. In case (ii), \citetn[Theorems~A.2 and~A.5 in the arXiv version]{CGPT} give the
corresponding upper and lower bounds with the integral over $D$.
In the lower bound, the sum of
$|Q|(\fint_Q\lambda_a)^{1-p/d}$ over interior grid cubes converges to this
integral by uniform continuity and the positive lower bound on $\lambda_a$,
also when $p>d$.
The uniform constants in these bounds agree by \cref{cor:fixed-n}.
\end{proof}

The corollary is a statement about expectations, under exactly the hypotheses
of \citet[Theorem~1.1]{HGT}; in the range $p\ge d/2$ some structural assumption
such as (ii) is needed for the upper bound \citep[Section~1]{HGT}. It does not
concern bipartite matching between two samples of a nonuniform law.

\emph{Dereich, Scheutzow and Schottstedt.} For $1\le p<d/2$,
\citetn[Theorem~2(i)]{dereich2013constructive} prove that
$N^{1/d}\bigl(\E W_p^p(\widehat\mu_N,U)\bigr)^{1/p}$ converges to a constant
$\kappa_p^{\rm unif}$ (we take the Euclidean norm), where $\widehat\mu_N$ is the empirical probability
measure of $N$ uniform points and $U$ the uniform probability on $[0,1)^d$. They
also prove convergence for a lower functional in which $U$ may be replaced by
any probability measure $U'$ with $U'\le U$ on $(0,1)^d$, the missing mass
being placed on the boundary, and they conjecture that the two constants
coincide \citep[Remark~2]{dereich2013constructive}. The upper constant satisfies
$(\kappa_p^{\rm unif})^p=e_*(p,d)$ by \cref{cor:fixed-n}. For the lower
constant we use the clipping argument with the boundary-source edges
removed.

For unit marks let $C_L$ be the infimum of the ordinary cost over couplings
with target $\nu_L$ and source on $\overline Q_L$ whose restriction to $Q_L$
is dominated by $\lambda_L$. This infimum is attained and has a measurable
optimizer by compactness and measurable selection on $\overline Q_L^2$.
Indeed, the marginal constraint can be tested against continuous nonnegative
functions supported in $Q_L$. We have $C_L\le U_L^1$. Delete the edges
starting on $\partial Q_L$ in an optimizer and multiply by $\alpha_L$ as in
\cref{lem:clipped-stationary}. The retained marginals are dominated by
$dx|_{Q_L}$ and $\nu_L$. If $M_L$ is the deleted mass then
\[
M_L\le \nu_L\{\rho_L\le R\}+R^{-p}C_L .
\]
Indeed, a boundary-source edge to a target with $\rho_L>R$ costs at least
$R^p$. The first term has expectation at most $2dRL^{d-1}$ by intensity one.
The stationarization of \cref{lem:clipped-stationary} applies to the retained
plan. Its energy is at most $L^{-d}\E C_L$, and its defect is at most
$L^{-d}\E[|\Sigma_L-L^d|+M_L]$. This tends to zero by first sending
$L\to\infty$ at fixed $R$ and then $R\to\infty$. Compactness gives
$e_*(p,d)\le\liminf L^{-d}\E C_L$. The upper bound follows from $C_L\le U_L^1$.

Let $f_N=\E\inf_{U'}W_p^p(U',\widehat\mu_N)$, with the constraint from
\citet{dereich2013constructive}. The cost as a function of the empirical
probability measure is convex by mixing plans together with their admissible
sources. Averaging over samples with one point omitted shows that $f_N$
is nonincreasing. Conditional on the Poisson count $N_L$, scaling the cube
and dividing by the common mass gives $\E C_L=L^p\E[N_L f_{N_L}]$, with
the zero-count contribution set to zero. The sequence $F_N=Nf_N$ satisfies
the hypotheses of \cref{lem:bi-dePoisson} below, since $f_N\le d^{p/2}$ and
$L^{p-d}\E F_{N_L}\to e_*(p,d)$. Thus $N^{p/d}f_N\to e_*(p,d)$, proving
$\underline{\kappa}_p^{\rm unif}=\kappa_p^{\rm unif}$.

\subsection{Exponential marks: bipartite matching}\label{subsec:bi-costs}
Fix $Q=(0,1)^d$. For each $n\ge1$ let $X_1,\ldots,X_n,Y_1,\ldots,Y_n$ be independent
uniform points in $Q$. For $\sharp\in\{\mathrm{per},\mathrm{cube},\mathrm{bd}\}$
let $c_{\rm per}=d_1^{\rm per}(x,y)^p$, $c_{\rm cube}=|x-y|^p$,
$c_{\rm bd}=c_{b,p,1}$ (and $c_{\sharp,L}$ the corresponding costs
$d_L^{\rm per}(x,y)^p$, $|x-y|^p$, $c_{b,p,L}$ on $Q_L$), and
\begin{equation}\label{eq:bi-fixed-cost}
F_n^\sharp=\E\Bigl[\min_{\sigma\in\mathcal S_n}\sum_{i=1}^nc_\sharp(X_i,Y_{\sigma(i)})\Bigr],\qquad F_0^\sharp=0.
\end{equation}
The boundary assignment equals the optimal \emph{partial} matching with
penalty $\rho_1(z)^p$ for every unmatched point: discard each pair using the
boundary alternative or, conversely, complete a partial matching by pairing
the remaining points through the boundary. For $p=2$ this is the boundary
convention of \citet[Appendix~A.2]{Xu2026}.

\begin{theorem}\label{thm:bi-equality}
For $d\ge3$ and $1\le p<\infty$, with $e_{\rm Exp}(p,d)$ the constant of
\cref{thm:main} for $W\sim\mathrm{Exp}(1)$,
\begin{equation}\label{eq:bi-equality}
\lim_{n\to\infty}n^{p/d-1}F_n^{\rm per}
=\lim_{n\to\infty}n^{p/d-1}F_n^{\rm cube}
=\lim_{n\to\infty}n^{p/d-1}F_n^{\rm bd}
=e_{\rm Exp}(p,d)\in(0,\infty).
\end{equation}
\end{theorem}
For the cube cost, the existence of the limit is due to \citet{GoldmanTrevisan}.
For $p=2$, the equality of the ordinary and boundary limits, for every
$d\ge3$, for two samples whose common size is Poisson, is obtained in
\citet[Appendix~A.2]{Xu2026} by combining his identity
with the quadratic comparison of \citet[Theorem~4.3]{HGT}; there the identification with the
constants of \citet{barthe2013combinatorial} is carried out for $d\ge5$.

Consider now the marked measure $\nu^W$ of \cref{subsec:model} with
$W\sim\mathrm{Exp}(1)$, let $N_L=\Poi(Q_L)$ be the number of its points in $Q_L$,
and write $H_{L,\rm per}=T_L^{\rm Exp}$, $H_{L,\rm cube}=U_L^{\rm Exp}$, $H_{L,\rm bd}=B_L^{\rm Exp}$
for its three costs \eqref{eq:torus-cost}--\eqref{eq:cost-boundary}.

\begin{lemma}\label{lem:bi-Xu}
For each $n\ge0$, $L>0$ and $\sharp$,
\begin{equation}\label{eq:bi-Xu}
\E[H_{L,\sharp}\mid N_L=n]=L^pF_n^\sharp,\qquad \E H_{L,\sharp}=L^p\E F_{N_L}^\sharp.
\end{equation}
\end{lemma}
\begin{proof}
Condition on $N_L=n>0$ and on the positions $Y_1,\dots,Y_n$ of the points in
$Q_L$, which are independent and uniform. Let $\Sigma=\sum_jE_j$ and $A_j=E_j/\Sigma$.
Then $\Sigma\sim\Gamma(n,1)$ and $A\sim\operatorname{Dirichlet}(1,\ldots,1)$ are independent
(\cref{rem:bi-Xu-exponentials}). By homogeneity of the transport cost in the
common mass,
$H_{L,\sharp}=\Sigma\operatorname{OT}_{c_{\sharp,L}}(L^{-d}dx|_{Q_L},\sum_jA_j\delta_{Y_j})$, so
$\E[H_{L,\sharp}\mid N_L=n,Y]=n\E_A\operatorname{OT}_{c_{\sharp,L}}(L^{-d}dx|_{Q_L},\sum_jA_j\delta_{Y_j})$.
By \cref{prop:bi-Xu-general}, applied to the bounded functions
$c_j=c_{\sharp,L}(\cdot,Y_j)$ and the uniform law on $Q_L$, the right side is the
expected optimal assignment cost of $n$ independent uniform points of $Q_L$ to
$Y_1,\dots,Y_n$. Averaging over $Y$ and scaling $Q_L$ to $Q$, which multiplies each
of the three pair costs by $L^{-p}$, gives the first identity; the case $n=0$
is trivial, and the second identity follows.
\end{proof}

\begin{lemma}\label{lem:bi-monotone}
For each $\sharp$, $f_n^\sharp:=F_n^\sharp/n$ is nonincreasing in $n\ge1$.
\end{lemma}
\begin{proof}
Let $\widehat\mu_{n+1},\widehat\nu_{n+1}$ be the empirical probability measures of
$X_1,\ldots,X_{n+1}$ and $Y_1,\ldots,Y_{n+1}$, and let $\widehat\mu_n^{(-j)},\widehat\nu_n^{(-j)}$
be those obtained by deleting the \emph{same} index $j$ from both samples. Then
$\widehat\mu_{n+1}=\frac1{n+1}\sum_j\widehat\mu_n^{(-j)}$ and likewise for $\widehat\nu_{n+1}$.
The optimal transport cost between probability measures is jointly convex for
any fixed pair cost, so
$\operatorname{OT}_{c_\sharp}(\widehat\mu_{n+1},\widehat\nu_{n+1})\le\frac1{n+1}\sum_j
\operatorname{OT}_{c_\sharp}(\widehat\mu_n^{(-j)},\widehat\nu_n^{(-j)})$. By the Birkhoff--von
Neumann theorem, the transport cost between two empirical measures with $k$
atoms each is $k^{-1}$ times the assignment cost; taking expectations gives
$f_{n+1}^\sharp\le f_n^\sharp$.
\end{proof}

\begin{lemma}\label{lem:bi-dePoisson}
Let $F_n\ge0$ satisfy $F_n\le Cn$ and $F_n/n$ nonincreasing, and let $d,p>0$. If,
for integers $M\to\infty$ and $N_M\sim\operatorname{Pois}(M^d)$,
\begin{equation}\label{eq:bi-dePoisson-hyp}
M^{p-d}\E F_{N_M}\longrightarrow e\in[0,\infty),
\end{equation}
then $n^{p/d-1}F_n\to e$ as $n\to\infty$ through all integers.
\end{lemma}
\begin{proof}
Put $f_n=F_n/n$. Fix $\varepsilon\in(0,1/2)$ and let $m=L^d$ with $L$ an integer. Choose
integers $M_\pm(L)$ with $M_\pm(L)/L\to(1\pm\varepsilon)^{1/d}$ and let
$N_\pm\sim\operatorname{Pois}(M_\pm^d)$. Poisson concentration gives
$\E[N_-\mathbf1_{\{N_-\le m\}}]=M_-^d(1+o(1))$ and $\E[N_+\mathbf1_{\{N_+\ge m\}}]=M_+^d(1+o(1))$,
with exponentially small complementary expectations. On $\{N_-\le m\}$,
$F_{N_-}\ge N_-f_m$, so
$L^pf_m\le L^p\E F_{N_-}/\E[N_-\mathbf1_{\{N_-\le m\}}]$, whose upper limit is at most
$e(1-\varepsilon)^{-p/d}$. On $\{N_+\ge m\}$, $F_{N_+}\le N_+f_m$, while
$\E[F_{N_+}\mathbf1_{\{N_+<m\}}]\le C\E[N_+\mathbf1_{\{N_+<m\}}]=o(M_+^{d-p})$; hence
$L^pf_m\ge L^p(\E F_{N_+}-o(M_+^{d-p}))/\E[N_+\mathbf1_{\{N_+\ge m\}}]$, whose lower limit
is at least $e(1+\varepsilon)^{-p/d}$. Letting $\varepsilon\downarrow0$, $(L^d)^{p/d}f_{L^d}\to e$.
For $L^d\le n\le(L+1)^d$, monotonicity gives $f_{(L+1)^d}\le f_n\le f_{L^d}$, and
$(L+1)/L\to1$ extends the limit to all $n$.
\end{proof}

\begin{proof}[Proof of \cref{thm:bi-equality}]
The law $\mathrm{Exp}(1)$ satisfies \eqref{eq:H}. By \cref{thm:main}, each
$L^{-d}\E H_{L,\sharp}$ converges to $e_{\rm Exp}(p,d)\in(0,\infty)$, and by
\eqref{eq:bi-Xu} this reads $L^{p-d}\E F^\sharp_{N_L}\to e_{\rm Exp}(p,d)$. For each
cost $0\le F_n^\sharp\le d^{p/2}n$, and \cref{lem:bi-monotone} gives the monotonicity
required by \cref{lem:bi-dePoisson}.
\end{proof}

\begin{corollary}\label{cor:BB}
Let $d\ge3$ and $1\le p<d/2$. Let $\beta_p(d)$ be the constant of
\citet{barthe2013combinatorial} for uniform samples, that is, the limit of
$n^{p/d-1}$ times the optimal matching cost of $n$ independent uniform points
with $n$ independent uniform points in $Q$, and let $\mathcal X,\mathcal Y$ be
independent Poisson processes of intensity $n\mathbf1_Q$ and $\mathcal L_{\partial Q}$ the
penalized boundary matching cost of \citet[(18)]{barthe2013combinatorial}
(denoted $L_{\partial Q}$ there). Then
$\beta_p'(d)=\lim_nn^{p/d-1}\E\mathcal L_{\partial Q}(\mathcal X,\mathcal Y)$ exists and
\[
\beta_p(d)=\beta_p'(d)=e_{\rm Exp}(p,d).
\]
Consequently, if $\mu$ is a probability measure on $\R^d$ with absolutely
continuous part $f\,dx$ and $\int|x|^\alpha d\mu<\infty$ for some
$\alpha>4dp/(d-2p)$, and $(X_i)_{i\ge1}$, $(Y_j)_{j\ge1}$ are independent with law $\mu$,
then almost surely
\begin{equation}\label{eq:BB-general}
\lim_{n\to\infty}n^{p/d-1}\min_{\sigma\in\mathcal S_n}\sum_{i=1}^n|X_i-Y_{\sigma(i)}|^p
=e_{\rm Exp}(p,d)\int_{\R^d}f^{1-p/d}\,dx.
\end{equation}
\end{corollary}
\begin{proof}
Let $M_n$ be the optimal matching cost of the two $n$-samples, so that
$\E M_n=F_n^{\rm cube}$. Replacing one point changes $M_n$ by at most $d^{p/2}$, so
the Efron--Stein inequality gives $\operatorname{Var}M_n\le Cn$. Since $p<d/2$,
$n^{p/d-1}n^{1/2}\to0$, hence $n^{p/d-1}(M_n-F_n^{\rm cube})\to0$ in $L^2$, and by
\cref{thm:bi-equality} $n^{p/d-1}M_n\to e_{\rm Exp}(p,d)$ in probability. The almost
sure limit $\beta_p(d)$ of \citet[Theorem~2]{barthe2013combinatorial} is
therefore $e_{\rm Exp}(p,d)$.

For $p\ge1$ the weight $2^{p-1}\wedge1$ in \citet[(18)]{barthe2013combinatorial}
equals one, so $\mathcal L_{\partial Q}(X,Y)$ is the minimum, over matchings of a subset of
$X$ with a subset of $Y$ of the same cardinality, of the sum of $|x-y|^p$ over
matched pairs plus $\rho_1(z)^p$ over unmatched points. For samples of the same
size this is the boundary assignment cost. Let $\mathcal X,\mathcal Y$ have $N$
and $N'$ points, $m=\min\{N,N'\}$, and let $X^m,Y^m$ be the first $m$ points of
each sample for a labelling independent of the positions. Since
$\rho_1\le1/2$, each unmatched point costs at most one, and adding or removing the
$|N-N'|$ surplus points changes the optimal cost by at most $|N-N'|$ in each
direction. Conditionally on $(N,N')$, $X^m,Y^m$ are independent uniform samples,
so $|\E\mathcal L_{\partial Q}(\mathcal X,\mathcal Y)-\E F_m^{\rm bd}|\le\E|N-N'|\le Cn^{1/2}$. By
\cref{thm:bi-equality}, $F_k^{\rm bd}\le Ck^{1-p/d}$ and
$k^{p/d-1}F_k^{\rm bd}\to e_{\rm Exp}(p,d)$; since $m/n\to1$ in probability and $N/n$
has bounded moments, $n^{p/d-1}\E F_m^{\rm bd}\to e_{\rm Exp}(p,d)$ by uniform
integrability. Finally $n^{p/d-1}n^{1/2}\to0$ because $p<d/2$.

Under the stated assumptions on $\mu$, \citetn[Theorem~2]{barthe2013combinatorial}
bound the upper limit in \eqref{eq:BB-general} by $\beta_p(d)\int f^{1-p/d}$ and the
lower limit from below by $\beta_p'(d)\int f^{1-p/d}$, almost surely. Since
$\beta_p(d)=\beta_p'(d)$, \eqref{eq:BB-general} follows.
\end{proof}

\begin{remark}
The common-count Poissonization in \eqref{eq:bi-Xu} is an exact representation
of the expected fixed-size assignment cost, valid for every $n$ and every
$p\ge1$. It differs from the comparison of two independent Poisson processes,
whose counts disagree by order $n^{1/2}$: repairing this discrepancy costs
$O(n^{1/2})$ in the unit cube, which is negligible against $n^{1-p/d}$ only when
$p<d/2$. Besides the range of \citet[Theorem~2]{barthe2013combinatorial}, this and
the variance bound in the first paragraph are the only places where the proof
of \cref{cor:BB} uses $p<d/2$; it is not a
limitation of \cref{thm:main} or \cref{thm:bi-equality}. For $p=2$ and
$d\ge5$ and compactly supported densities, \eqref{eq:BB-general} is
\citet[Corollary~4]{Xu2026}.
\end{remark}

\subsection{Brownian interlacements}\label{subsec:interlacements}
We follow \citet[Section~2]{Sznitman2013}. Let $W^*$ be the space of doubly
infinite continuous trajectories in $\R^d$, $d\ge3$, tending to infinity at
$\pm\infty$, modulo time shift, and for compact $K\subset\R^d$ let $W^*_K\subset W^*$ be the set
of trajectories that visit $K$. Brownian interlacements are given by a Poisson
point process $\tilde\omega=\sum_i\delta_{(w^*_i,\alpha_i)}$ on $W^*\times[0,\infty)$ with intensity
$\mathsf n\otimes d\alpha$, where $\mathsf n$ is the $\sigma$-finite measure of
\citet[Theorem~2.2]{Sznitman2013}; by \citet[(2.7) and (2.22)]{Sznitman2013},
$\mathsf n(W^*_K)=\operatorname{cap}(K)$. The occupation
measure at level one is
\[
\mathcal L_1=\sum_{i:\alpha_i\le1}\int_{\R}\delta_{w_i(s)}\,ds
\]
\citep[(2.37)]{Sznitman2013}, a random locally finite measure with intensity
$dy$ \citep[(2.39)]{Sznitman2013}.

\begin{lemma}\label{lem:interlacements}
Let $d\ge3$. The random measure $\mathcal L_1$ satisfies \ref{A1} and the concentration
estimate \eqref{eq:A2} with $\alpha=2$, which is \ref{A2} when $d\ge5$. Its law is invariant under $x\mapsto-x$ and mixing, hence ergodic, under
translations. With positive probability $\mathcal L_1(B_1)=0$.
\end{lemma}
\begin{proof}
\emph{Invariance.} The law of $\tilde\omega$ is invariant under translations and under
linear isometries of $\R^d$ acting on trajectories \citep[Proposition~2.4]{Sznitman2013},
and $\mathcal L_1$ is an equivariant function of $\tilde\omega$: translating or reflecting all
trajectories translates or reflects $\mathcal L_1$. With the intensity $dy$ this gives
\ref{A1} and reflection invariance.

\emph{Concentration.} \citetn[Lemma~4.7]{HGT} give \eqref{eq:A2} with $\alpha=2$ for
$q\ge2$ (see also \citep[Lemma~4.3]{MarianiTrevisan}); the case $q\in[1,2)$
follows by H\"older's inequality.

\emph{Mixing.} For compact $K$, the restriction of $\mathcal L_1$ to $K$ depends only on
the restriction of $\tilde\omega$ to $W^*_K\times[0,1]$, since a trajectory that does not
visit $K$ does not charge $K$. Let $E_1,E_2$ be events determined by
$\mathcal L_1|_K$, and $E_2^x$ the event that the translate of $\mathcal L_1$ by $x$ lies in $E_2$;
it is determined by the restriction of $\tilde\omega$ to $W^*_{K+x}\times[0,1]$. The
restrictions of $\tilde\omega$ to $(W^*_K\setminus W^*_{K+x})\times[0,1]$,
$(W^*_{K+x}\setminus W^*_K)\times[0,1]$ and $(W^*_K\cap W^*_{K+x})\times[0,1]$ are independent. Replacing
$\tilde\omega$ by $0$ on the third set changes $\mathbf1_{E_1}$ and $\mathbf1_{E_2^x}$ only on the event
that $\tilde\omega$ charges it, and after this replacement they are independent.
Hence
\[
\bigl|\mathbb P(E_1\cap E_2^x)-\mathbb P(E_1)\mathbb P(E_2)\bigr|\le4\,\mathsf n(W^*_K\cap W^*_{K+x}).
\]
A trajectory visiting both $K$ and $K'=K+x$ visits $K'$ after its first visit to
$K$, or visits $K$ after its first visit to $K'$. By
\citet[(2.22)]{Sznitman2013}, the trajectories of $W^*_K$ after their first visit to
$K$ have law $P_{e_K}$, Brownian motion started from the equilibrium measure
$e_K$ of $K$, of mass $\operatorname{cap}(K)$. Therefore
\[
\mathsf n(W^*_K\cap W^*_{K'})\le\operatorname{cap}(K)\sup_{y\in K}P_y[H_{K'}<\infty]
+\operatorname{cap}(K')\sup_{y\in K'}P_y[H_K<\infty],
\]
where $H$ denotes hitting times. Since Brownian motion is transient for $d\ge3$
and $\operatorname{cap}(K')=\operatorname{cap}(K)$, both terms tend to zero as $|x|\to\infty$. Thus
$\mathbb P(E_1\cap E_2^x)\to\mathbb P(E_1)\mathbb P(E_2)$ for events determined by the restriction of
$\mathcal L_1$ to a compact set, and by approximation for all events, which is mixing.
The same argument is used by \citet[Proposition~1.5]{Li2019} for the
interlacement set.

\emph{Vacant balls.} The support of $\mathcal L_1$ is the set of points visited by
the trajectories with $\alpha_i\le1$ \citep[(2.40)]{Sznitman2013}, and the probability that
no such trajectory visits $\overline B_1$ is $e^{-\operatorname{cap}(\overline B_1)}>0$
\citep[(2.32)]{Sznitman2013}.
\end{proof}

\begin{corollary}\label{cor:interlacements}
Let $d\ge5$ and $1<p<\infty$, and let $\nu=\mathcal L_1$ be the occupation measure of
Brownian interlacements at level one. Then the optimal stationary coupling of
$dx$ and $\mathcal L_1$ is unique and induced by an equivariant map, and the periodic,
ordinary and boundary specific costs converge, along all real $L$, to the same
limit $e_{\mathcal L_1}(p,d)\in(0,\infty)$.
\end{corollary}
\begin{proof}
By \cref{lem:interlacements}, \ref{A1}--\ref{A2} hold with $\alpha=2<d-2$, and
\cref{prop:centering}(b) gives \eqref{eq:centering}. \Cref{thm:general} applies;
$\mathcal L_1$ is not Lebesgue measure by the last assertion of
\cref{lem:interlacements}.
\end{proof}

For $p=2$, \cref{cor:interlacements} is \citet[Theorem~4.3]{HGT}, where the
interlacement occupation measure is one of the main examples. Since
$\mathcal L_1$ is diffuse, the case $p=1$ is not covered: we do not know whether the
optimal stationary coupling is unique.

\appendix
\section{Xu's averaging identity}\label{app:Xu}
For completeness we prove the identity used in \cref{lem:bi-Xu}, following
\citet[Theorem~2, Section~2.1 and Appendix~A.1]{Xu2026}, for arbitrary
integrable costs.

Let $(\mathsf X,\mathcal A,\mu)$ be a probability space, $n\ge1$, and let
$c_j:\mathsf X\to\R$ be measurable with $\int|c_j|\,d\mu<\infty$ for $j=1,\ldots,n$. For $w$
in the simplex $\Delta_{n-1}=\{w_j\ge0:\sum_jw_j=1\}$ let
\begin{equation}\label{eq:bi-Xu-general-T}
\mathcal T_c(\mu,w)=\inf\Bigl\{\int_{\mathsf X}\sum_{j=1}^nc_j\alpha_j\,d\mu:\
\alpha_j\ge0,\ \sum_j\alpha_j=1\ \mu\text{-a.e.},\ \int\alpha_j\,d\mu=w_j\Bigr\}.
\end{equation}
For $c_j=c(\cdot,y_j)$ this is the semi-discrete transport cost from $\mu$ to
$\sum_jw_j\delta_{y_j}$. The function $w\mapsto\mathcal T_c(\mu,w)$ is finite and convex on
the simplex (mixtures of admissible allocations are admissible). A finite
convex function is continuous on the relative interior of each face of the
simplex, so $\mathcal T_c(\mu,\cdot)$ is Borel.

\begin{proposition}\label{prop:bi-Xu-general}
If $X_1,\ldots,X_n$ are independent with law $\mu$ and
$A\sim\operatorname{Dirichlet}(1,\ldots,1)$, then
\begin{equation}\label{eq:bi-Xu-general-identity}
\E\min_{\sigma\in\mathcal S_n}\sum_{i=1}^nc_{\sigma(i)}(X_i)=n\,\E\,\mathcal T_c(\mu,A).
\end{equation}
\end{proposition}

A cost matrix $(C_{ij})_{1\le i\le N,1\le j\le n}$ is \emph{generic} if every simple
alternating cycle in the complete bipartite graph has nonzero alternating cost
sum.

\begin{lemma}\label{lem:bi-Xu-bijection}
Let $n\ge2$, $k\ge0$, $N=n-1+k$, and let $(C_{ij})$ be generic. For $I\subset\{1,\ldots,N\}$
with $|I|=n-1$, let $D_j(I)$ be the minimal cost of matching the sources in $I$
bijectively with the targets other than $j$. For $i\notin I$ let
$J_I(i)=\operatorname{arg\,min}_j\{C_{ij}+D_j(I)\}$ and
$\chi_j(I)=|\{i\notin I:J_I(i)=j\}|$. Then these minimizers are unique, and
$I\mapsto(\chi_1(I),\ldots,\chi_n(I))$ is a bijection onto
$\{r\in\mathbb Z_{\ge0}^n:\sum_jr_j=k\}$.
\end{lemma}
\begin{proof}
Fix such an $r$. Consider the transportation problem with $N$ sources of unit
mass and target $j$ of mass $r_j+\tau$, $\tau=(n-1)/n$; both sides have mass $N$.
Let $t_{ij}$ be optimal and choose dual variables $u_i,q_j$, $q_n=0$, with
\begin{equation}\label{eq:bi-Xu-dual}
u_i\le C_{ij}+q_j,\qquad t_{ij}>0\Rightarrow u_i=C_{ij}+q_j.
\end{equation}
The graph of edges with $t_{ij}>0$ contains every vertex and has no cycle, since
a cycle would consist of dual-equality edges, contradicting genericity. It is
connected: if a component contains $b$ targets, its target mass
$\sum r_j+b\tau$ equals its integer source mass, so $n\mid b$ since
$\gcd(n-1,n)=1$, whence $b=n$. Thus it is a spanning tree with $N+n-1$ edges.
Call a source split if it has at least two positive edges, and let $s$ be their
number. Counting edges, $N+s\le N+n-1$, so $s\le n-1$. If $\ell_j$ unsplit sources
are sent to $j$, the remaining demand $r_j+\tau-\ell_j$ is nonnegative and of the form
integer plus $\tau$, hence at least $\tau$; the split sources carry exactly this
demand, so $s\ge n\tau=n-1$. Hence $s=n-1$, each split source has exactly two
positive edges, and $\ell_j=r_j$.

Let $I$ be the set of split sources. Contracting each of them to an edge
yields a tree on the $n$ targets. Rooting it at $j$ and matching each split
source to the child endpoint of its edge assigns $I$ bijectively to the targets
other than $j$ along dual-equality edges, so the dual bound is attained:
\begin{equation}\label{eq:bi-Xu-Dj}
D_j(I)=\sum_{i\in I}u_i-\sum_{\ell\ne j}q_\ell,\qquad D_j(I)-D_n(I)=q_j.
\end{equation}
For an unsplit source $i$, its positive edge is its unique dual-equality edge,
since another one would close a cycle with the spanning tree. By
\eqref{eq:bi-Xu-Dj}, minimizing $C_{ij}+D_j(I)$ is minimizing $C_{ij}+q_j$, so $J_I(i)$
is the target of its transport edge and $\chi(I)=\ell=r$. This proves surjectivity.
For every base $I$, two minimizers $J_I(i)$ would give two optimal full
matchings of $I\cup\{i\}$; their symmetric difference is a union of alternating
cycles, and swapping either matching along one of them cannot lower its cost,
so that cycle has alternating sum both $\ge0$ and $\le0$, i.e.\ zero,
contradicting genericity. Finally there are
$\binom{N}{n-1}=\binom{n+k-1}{n-1}$ bases and as many weak compositions of $k$ into
$n$ parts, so the surjection is a bijection.
\end{proof}

\begin{proof}[Proof of \cref{prop:bi-Xu-general}]
For $n=1$ both sides equal $\int c_1\,d\mu$. Let $n\ge2$ and assume first that
$c_j(X)-c_\ell(X)$ has a nonatomic law for $j\ne\ell$; then all cost matrices
obtained from independent sources are generic almost surely (condition on all
sources of a given cycle but one).

Condition on $X_1,\ldots,X_{n-1}$, let $D_j$ be the minimal cost of matching them
to all targets but $j$, and let $j_*(x)$ be the $\mu$-a.e.\ unique minimizer of
$c_j(x)+D_j$, which is the label given to an additional source at $x$ by an
optimal full matching. Let $A_j=\mu\{j_*=j\}$. For any admissible $\alpha$ with
masses $A$,
$\int c_{j_*}\,d\mu=\int\min_j(c_j+D_j)\,d\mu-\sum_jD_jA_j\le\int\sum_jc_j\alpha_j\,d\mu$,
so $\mathcal T_c(\mu,A)=\int c_{j_*}\,d\mu$. By genericity the optimal assignment
$\sigma^*$ of $X_1,\ldots,X_n$ is a.s.\ unique (two optimal assignments would produce
a zero-cost alternating cycle, as in the proof of \cref{lem:bi-Xu-bijection}),
and it is equivariant under permutations of the sources, so the pairs
$(X_i,\sigma^*(i))$ have the same law and the expected total is
$n\E c_{\sigma^*(n)}(X_n)$. Since the optimum equals $\min_j(c_j(X_n)+D_j)$ with a unique
minimizer, $\sigma^*(n)=j_*(X_n)$, and
$\E[c_{\sigma^*(n)}(X_n)\mid X_1,\ldots,X_{n-1}]=\mathcal T_c(\mu,A)$. Hence
\begin{equation}\label{eq:bi-Xu-to-random-A}
\E\min_\sigma\sum_ic_{\sigma(i)}(X_i)=n\,\E\,\mathcal T_c(\mu,A).
\end{equation}
To identify the law of $A$, fix $k\ge1$ and add $k$ independent sources, each
choosing a label by the rule $j_*$. Conditionally on the base sample the count
vector is multinomial with parameters $(k;A)$. On the other hand, regarding the
$N=n-1+k$ sources as exchangeable and choosing a base uniformly among the
$\binom{N}{n-1}$ subsets, \cref{lem:bi-Xu-bijection} shows that the count vector is
uniform on the weak compositions of $k$. Hence, for $\sum_jr_j=k$,
\begin{equation}\label{eq:bi-Xu-moment}
\E\prod_jA_j^{r_j}=\frac{(n-1)!\prod_jr_j!}{(n+k-1)!},
\end{equation}
which are the moments of the uniform law on $\Delta_{n-1}$. Moments determine laws
on the compact simplex, so $A\sim\operatorname{Dirichlet}(1,\ldots,1)$.

For general costs, enlarge the space by independent uniform $Z\in[0,1]^n$ and
replace $c_j$ by $c_j+\epsilon z_j$. The assignment minimum increases by at most
$n\epsilon$. If $\mathcal T_\epsilon(w)$ denotes the cost \eqref{eq:bi-Xu-general-T} on
$\mathsf X\times[0,1]^n$ for the costs $c_j+\epsilon z_j$, then
$\mathcal T_c(\mu,w)\le\mathcal T_\epsilon(w)\le\mathcal T_c(\mu,w)+\epsilon$ (average
over $z$ for the lower bound, lift an allocation independently of $z$ for the
upper bound). Let $\epsilon\downarrow0$.
\end{proof}

\begin{remark}\label{rem:bi-Xu-exponentials}
If $E_1,\ldots,E_n$ are independent $\mathrm{Exp}(1)$, $\Sigma=\sum_jE_j$ and $A_j=E_j/\Sigma$,
the change of variables $(E_j)=(\Sigma A_j)$ turns the joint density into
$e^{-\Sigma}\Sigma^{n-1}$ on $(0,\infty)\times\Delta_{n-1}$, which factors into a
$\Gamma(n,1)$ density for $\Sigma$ and the uniform density $(n-1)!$ on the simplex
for $A$. Thus $\Sigma$ and $A$ are independent, $\E\Sigma=n$ and
$A\sim\operatorname{Dirichlet}(1,\ldots,1)$.
\end{remark}

\section*{Declaration on the use of AI}
The starting point of this work was the preprint of
\citet{HW}, combined with the recent bridge between bipartite and semi-discrete
matching due to \citet{Xu2026} we then prompted the LLMs
 to use these as a starting point to extend the result from \cite{HGT} to every $p\ge 1$ and also to the bi-partite problem,
  which they did relatively quickly. We checked the proofs at a
relatively detailed level and prompted further the models for simplifications and extensions.
 The authors take full responsibility for the
content of the paper and will provide a digested version in the near future.

\end{document}